\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=31mm,vmargin=30mm,headheight=16pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{18,44,70}
\definecolor{sea}{RGB}{0,98,91}
\definecolor{rust}{RGB}{154,58,23}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Deterministic Graph Canonization in n\string^(O(log h)) Time for Graphs Excluding a Topological K\string_h},
pdfauthor={David Ganz},pdfsubject={Restricted composition factors and local permutation groups},
pdfkeywords={graph canonization, topological minors, permutation groups, labeling cosets}}
\pdftrailerid{}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Aut}{Aut}

\newcommand{\Gd}{\widehat{\Gamma}_d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt,leftmargin=*}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Deterministic Graph Canonization in\\[4pt]
 \(n^{O(\log h)}\) Time for Graphs Excluding\\[4pt] a Topological \(K_h\)\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}

\begin{abstract}
We give a deterministic algorithm that computes a canonical form of an \(n\)-vertex graph containing no subdivision of \(K_h\) in time \(n^{O(\log h)}\). It returns a labeling and generators of the automorphism group and does not require \(h\) as input.

The main group-theoretic step canonizes a multiset of injections into a common point set. Each injection is specified up to a permutation group on its positions. If every composition factor of the group acting on the common points embeds in \(S_d\), the running time is \(N^{O(\log d)}\) in the explicit input size \(N\). The local position groups are unrestricted. In a row of the incidence matrix, each injection marks at most one position. This makes a histogram on kernel orbits a complete invariant for the last step of the recursion.

We adapt the alternating-quotient recursion of Note 000178 to canonical images and use invariant cores to assemble graph pieces. The same bound in input size holds for explicit relational structures of arbitrary arity whose Gaifman graphs satisfy the exclusion.
\end{abstract}
{\small\tableofcontents}
\clearpage
\section{Introduction}\label{sec:intro}

Delete a vertex set \(D\) from a connected graph. Each component left behind meets \(D\) through a set of neighbors. Suppose we have already canonized each component together with this boundary. To put the pieces back together, we must choose one numbering of \(D\) compatible with all the boundary maps. Even the same subset of \(D\) may support many components, and a component may allow only a proper subgroup of the permutations of that subset.

We let a component specify an injection into \(D\) modulo its boundary symmetries. These symmetries can be large. The key restriction is on the group acting on \(D\).

\begin{main}\label{thm:graph}
There is a deterministic algorithm on finite simple graphs which returns a labeled copy on \([n]\), a map to that copy and generators of the automorphism group. Isomorphic graphs have identical labeled copies. On every \(n\)-vertex graph excluding a subdivision of \(K_h\), for \(n\ge2\) and \(h\ge3\), its running time is
\[
 n^{O(\log h)}.
\]
The algorithm is independent of \(h\). The assertion includes vertex colors and colors on the two orientations of each edge, with fixed color names and a polynomial allowance for the explicit color data.
\end{main}

Write \(\Gd\) for the class of finite groups each of whose composition factors is isomorphic to a subgroup of \(S_d\). We take \(d\ge2\). Permutation groups are supplied by generators. We compose maps from left to right. Throughout, \(N\ge2\) denotes total explicit input length when a bound uses this letter.

\begin{main}\label{thm:local}
Let \(H\le\Sym(U)\) belong to \(\Gd\). For each type \(i\) fix any group \(\Theta_i\le S_{b_i}\). A record of type \(i\) is the set of maps \(\Theta_i x\) for an injection \(x:[b_i]\longrightarrow U\). A finite multiset of typed records under the action
\[
                 \Theta_i x\longmapsto\Theta_i xg,\qquad g\in H,
\]
admits deterministic canonization in \(N^{O(\log d)}\) time. The output includes a transporter and generators of the full stabilizer in \(H\).
\end{main}

The type includes its group on the prescribed positions. A change of generators of the same group has no effect. No bound in terms of \(d\) is assumed on the numbers of positions, the multiplicities or the composition factors of the \(\Theta_i\).

\begin{main}\label{thm:string}
Given \(H\le S_n\) in \(\Gd\), a string on \([n]\) can be canonized under \(H\) in deterministic time \(n^{O(\log d)}\) times a polynomial in the explicit input length. The output includes the full transporter coset.
\end{main}

A canonical image is a member of the orbit chosen constantly on the orbit. The choice need not be the lexicographic minimum among all orbit members. In Theorem~\ref{thm:graph} the chosen object is the whole labeled graph. Comparing two outputs and composing the labeling maps gives an isomorphism test with witnesses.

\subsection{Earlier work and scope}

Luks reduced isomorphism of bounded-valence graphs to permutation groups with restricted composition factors~\cite{Luk82}. Babai and Luks obtained polynomial-time canonical labeling at each fixed degree~\cite{BL83}. For general graphs Babai's quasipolynomial isomorphism algorithm~\cite{Bab16,Hel17} was followed by a separate canonization construction~\cite{Bab19}. A two-input test may anchor an object in the first graph and seek an image in the second. A one-input construction must also control how the anchor changes under relabeling.

Grohe, Neuen and Schweitzer obtained an \(n^{\operatorname{polylog}(d)}\) isomorphism test for maximum degree \(d\)~\cite{GNS}. Hajiaghayi and JafariRaviz~\cite{HJ} and Claude's Note 000178~\cite{A} give \(n^{O(\log d)}\) bounds for isomorphism using different recursions. Liston's November 2026 preprint~\cite{Liston} gives the general \(n^{O(\log n)}\) graph and string canonization bound using inherited decompositions. The parameter of Theorem~\ref{thm:string} is the composition bound, which can remain small as \(n\) grows.

Theorem~\ref{thm:local} includes colored hypergraphs of unbounded rank by taking symmetric position groups. See Neuen~\cite{NeuHyper} for the restricted-group hypergraph isomorphism problem. On inverting the injections onto their supports we obtain labeling cosets. This connects the theorem to the methods of Schweitzer and Wiebking~\cite{SW} and Wiebking~\cite{Wie}. We use a single incidence array even when different records have different groups on their positions.

Grohe and Marx~\cite{GM} developed a structure theorem and an isomorphism test for graphs excluding a topological subgraph. The closure theorems of Grohe, Neuen and Wiebking~\cite{GNW} and Neuen~\cite{NeuenTopo} give the structural inputs used here. We follow the choice of cores and the last expansion in Ye, Chu and Zhang~\cite{YCZ}. Their isomorphism result has parameter dependence \(h^{O(\log h)}n^{O(1)}\). Our canonization theorem has an exponent of \(n\) depending on \(h\). In particular it leaves open their fixed-parameter question for canonical labeling. For exclusion of an ordinary minor, fixed-parameter canonization is known by Lokshtanov, Marcin Pilipczuk, Micha{\l} Pilipczuk and Saurabh~\cite{LPPS}.

\subsection{Proof structure}

We use the classification of finite simple groups. The chain count, the homogeneous-configuration bound and the matching of parts are due to~\cite{A}. Appendices~\ref{app:chains}--\ref{app:arrays} give proofs with the conventions used here. We develop the passage from pinned tuples to a covariant family, the restriction of a preliminary coset to the allowed action and the terminal calculation for local groups.

First, with an oracle for canonical labeling of certain seven-ary configurations, we prove a row reduction whose cost has the required dependence on \(d\). On reaching one row we invoke the ordinary string version of that reduction on a string of histograms. Second, we bound the few large queries by a procedure that halves the maximum permitted size. Only after closing this recurrence do we apply the result to the decomposition tree.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=ink!55,fill=ink!3,rounded corners=2pt,align=center,minimum height=10mm,text width=42mm},arr/.style={-{Stealth[length=2mm]},thick,draw=sea}]
\node[box] (p) at (0,0) {Common coordinates\\for pins};
\node[box] (d) at (5,0) {One covariant\\coset};
\node[box] (r) at (10,0) {Row reduction\\with queries};
\node[box] (q) at (10,-1.9) {Halving and\\query count};
\node[box] (l) at (5,-1.9) {Local symmetries\\and multisets};
\node[box,draw=sea,fill=sea!6] (g) at (0,-1.9) {Invariant cores\\and gluing};
\draw[arr] (p)--(d);\draw[arr] (d)--(r);\draw[arr] (r)--(q);
\draw[arr] (q)--(l);\draw[arr] (l)--(g);
\end{tikzpicture}
\caption{The order of the reductions. The row reduction bounds the size of its queries before any estimate on their cost is substituted.}
\label{fig:depend}
\end{figure}

\section{Images and transporter cosets}\label{sec:choices}

All logarithms are binary unless written \(\ln\). Permutations act on the right, so \(a^{gh}=(a^g)^h\) and \(x^g(a^g)=x(a)\) for a string. The group induced on an invariant set \(E\) is \(G^E\). The setwise and pointwise stabilizers are denoted by \(G_E\) and \(G_{(E)}\), respectively. For an invariant window \(W\), \(\Aut_G^W(x)\) fixes the letters of \(x\) there and may act freely subject to membership in \(G\) elsewhere. The desired family is
\[
 C(x)=\{g\in G:x^g|_W=x^*|_W\}
     =\Aut_G^W(x)g_0=g_0\Aut_G^W(x^{g_0})
\]
for one map \(g_0\) to the chosen image. For the full transporter set the identity
\begin{equation}\label{eq:covariance}
              C(x^h)=h^{-1}C(x)\qquad(h\in G)
\end{equation}
is equivalent to constancy of the image. With a separately numbered target we use the same convention for bijections to that target.

\subsection{Representation and elementary operations}

We use polynomial-time stabilizer-chain algorithms~\cite{Sim70,FHL80,Ser03}. These supply orders, membership tests, orbits, transporters of single points and ordered tuples, pointwise stabilizers and compressed generators. For an explicitly given action on another domain, adjoin that domain to the original one and compute the kernel by fixing its points. Lift a prescribed image element by assigning those images successively. The preimage of a subgroup of the image is generated by lifts of its supplied generators together with the kernel. These operations do not assume an algorithm for arbitrary subgroup intersection.

Whenever a decision depends on a group on an ordered set, first use the following canonical presentation. At each level of the chain fixing successive initial segments, take for every possible image of the next point the least permutation realizing it. Greedily choose subsequent images by orbit tests in successive point stabilizers. The resulting transversals generate by stripping off the first moved point. The same method gives the least element of a specified coset. Intermediate generating lists are compressed after each operation. In particular, relabeling a string while keeping a subgroup literally fixed cannot influence the procedure through a change of generators.

Orders on all fixed domains, including slots in auxiliary constructions, are part of the algorithm. A choice may use a point number on a common target. An order on a source with no given identification is used only to select one representative of a family whose entire target action is retained.

\begin{lemma}[Composition of choices]\label{lem:choices}
The following three operations preserve \eqref{eq:covariance} and give the entire transporter coset.
\begin{enumerate}[label=(\roman*)]
\item Read one invariant window, shift the whole string to its chosen image there, and continue on the remaining window in the target stabilizer.
\item For a fixed subgroup \(H\le G\) partition \(G=\bigsqcup_i g_i H\), solve on \(x^{g_i}\) under \(H\), and keep all trials attaining the least output.
\item Given any covariant nonempty coset \(B(x)g\subseteq G\), continue just once on \(x^g\) under \(g^{-1}B(x)g\).
\end{enumerate}
In (iii) the preliminary coset must be a function of the letters on the window being solved.
\end{lemma}

\begin{proof}
In (i), maps to the first image differ on the right by its stabilizer. The second call removes exactly this ambiguity. In (ii), left multiplication by \(h\) permutes the trial cosets, changing their representatives only on the right by elements of \(H\). Every map to the selected output is retained, since in its trial the selected image is attainable and that trial has the same chosen image as any other trial in the same \(H\)-orbit.

For (iii) put \(B=B(x)\). Covariance implies \(\Aut_G^W(x)\le B\). Under a shift by \(h\), the new representative is \(h^{-1}bg\) for some \(b\in B\), the new source subgroup is \(h^{-1}Bh\), and the continuation group is unchanged. The shifted strings differ there by \(g^{-1}bg\). Thus the answer, translated back by \(g\), is covariant. All transporters to the resulting image lie in the preliminary coset since they differ on the left by elements of \(\Aut_G^W(x)\).
\end{proof}

In (ii) the trial algorithm need not minimize over the \(H\)-orbit. If another trial can realize a winning image then the two \(H\)-orbits coincide. For a union of tied families \(B_i g_i\) known to be one coset, take a representative \(g_*\) and generate the source group by the \(B_i\) and \(g_i g_*^{-1}\). We will also use this observation for trials indexed by tuples.

\subsection{Composition factors and primitive groups}

We use closure of \(\Gd\) under subgroups, quotients and extensions~\cite{Luk82,GNS}. For the subgroup assertion one can use the fact that a simple section of \(S_d\) embeds into \(S_d\). To see this, take a subgroup of smallest order mapping onto the simple group. For a nonabelian simple image, if the kernel is transitive on every orbit of the subgroup, a stabilizer of any moved point still maps onto the image, a contradiction. On an orbit where the kernel is intransitive the action on its orbits embeds the image. For a cyclic simple section its prime order is at most \(d\). Intersect a composition series with the subgroup to finish.

The thickness \(\theta(P)\) is the largest \(k\ge5\) with \(A_k\) a section of \(P\), or four if none exists. For \(M\triangleleft P\),
\[
 \theta(P)=\max\{\theta(M),\theta(P/M)\}.
\]
Indeed for a simple quotient of \(Y\le P\) the image of \(Y\cap M\) is either trivial or the whole quotient. In particular \(\theta(P)\le\max(4,d)\) for \(P\in\Gd\), by the order of \(A_{d+1}\) when \(d\ge4\).

We use two order bounds in the form of~\cite[\S13]{A}. We can increase \(d\) to six at constant cost in the exponent.
\begin{enumerate}[label=(\alph*)]
\item For \(P\le S_r\) in \(\Gd\) and \(d\ge6\), \(|P|\le d^{r-1}\) if \(r\ge1\)~\cite{BCP82,GNS}.
\item For primitive \(P\le S_m\) in \(\Gd\), either \(|P|\le m^{O(\log d)}\), or the domain has a presentation
\begin{equation}\label{eq:cameron}
  \binom{[k]}{j}^{\,r},\qquad
  A_k^r\le P\le S_k\wr S_r,\qquad k\ge8,\quad 1\le j\le k/2
\end{equation}
in product action. Here the notation for the domain means the Cartesian power of the set of \(j\)-subsets.
\end{enumerate}
For (b) use the type bounds of Grohe, Neuen and Schweitzer~\cite[Theorem 3.4 and Lemmas 3.7--3.10]{GNS}. Their large almost simple and product cases have the alternating subset actions as socle factors. In the range \(k\ge8\) the normalizer on a primitive subset domain is induced by \(S_k\). Indeed automorphisms of \(A_k\) are induced by \(S_k\), and a permutation centralizing the action sends a set to a fixed point of its stabilizer. The half-size case has a complement block system and cannot occur in a primitive product action. For \(k<8\) the order is at most \((7!)^r d^{r-1}=m^{O(\log d)}\), since \(m\ge2^r\). For unrestricted groups we also use the primitive order bound of Cameron and Mar\'oti~\cite{Cam81,Mar02}.

\begin{lemma}[Recognizing the subset action, cf.\ {\cite[\S11]{A}}]\label{lem:recognize}
A presentation \eqref{eq:cameron}, if one exists, can be found deterministically in polynomial time.
\end{lemma}
\begin{proof}
In the desired presentation declare two points adjacent if they differ by one exchange in one coordinate. The ordered adjacent pairs form a single orbital, since primitivity forces transitivity on coordinates and the independent alternating groups are transitive on the exchanges. Try each orbital as this graph. Its distance is the sum of the numbers of exchanges required in the coordinates.

Fix a vertex \(v\) and two of its neighbors obtained by replacing the same letter \(a\) in coordinate \(i\) by distinct outside letters. The three vertices have as common neighbors precisely the other replacements of this kind. Indeed a neighbor of \(v\) adjacent to both replacements must change the same coordinate, and must either delete the same letter or add both distinct new letters, the latter being impossible. Thus the two chosen neighbors and the common neighbors recover the whole list of replacements. The vertices closer to \(v\) than to at least one member of the list are exactly those containing \(a\) in coordinate \(i\). For the forward implication compare the intersection sizes. For the converse a set containing \(a\) misses at least one outside letter since \(j\le k-j\).

Try all triples of vertices. Orbit the resulting subset, stopping if more than \(m\) images occur. In a successful trial these are the \(rk\le m\) coordinate-letter sets. Two distinct such sets \(X,Y\) come from different coordinates exactly when \(m|X\cap Y|=|X||Y|\), by independence across coordinates and strict negative correlation within one coordinate. This recovers all coordinates and point descriptions. Verify the bijection, the induced actions of generators and inclusion of generators of the alternating base by membership tests. Choose the first verified presentation using only the ordered action. This proves the assertion.
\end{proof}

\section{An equivariant search with pinned tuples}\label{sec:pins}

In the isomorphism problem one input can guide the choice of a tuple whose
images are to be compared. In canonization a choice of this kind can change
when the input is relabeled. We retain a family of tuples and use one set of
coordinates for all the members that survive a round. The progress argument
uses the five-letter permutation group of \cite[\S7]{A}. We will have to
realize its elements by comparing two runs of the search on the \emph{same}
string. For this purpose we distinguish the individual orbits read during a
round from the larger sets selected for reading.

\subsection{The two actions and the cost of a call}

Let $G$ be a permutation group of degree at most $n$, where $n\ge 2$, and
let $\Omega$ be a $G$-invariant window of at most $n$ cells. The string
$x$ has letters on $\Omega$. There is also an action on a set $\Gamma$
of $k$ points, partitioned into $\mathcal P=\{\Gamma_1,\ldots,\Gamma_s\}$
with $|\Gamma_i|\ge 8$. Write
\[
 S_{\mathcal P}=\{q\in\Sym(\Gamma):\mathcal P^q=\mathcal P\},
 \qquad
 A=\prod_{i=1}^s\Alt(\Gamma_i).
\]
Here $A$ is normal in $S_{\mathcal P}$. We use the following definitions
from \cite[\S7]{A}.

\begin{definition}
A \emph{giant representation} is a homomorphism
$\phi\colon G\longrightarrow S_{\mathcal P}$ with $A\le\phi(G)$.
Put $K=\ker\phi$. For a tuple $\tau$ on $\Gamma$ write
$\tau^g=\tau^{\phi(g)}$ when $g\in G$. A \emph{reduced call} is a
canonization on an $L$-invariant subwindow of $\Omega$ under a group
$L\le G$ satisfying
\[
 \phi(L)\cap A=1,\qquad
 L\cap K=\Aut_K(y)\quad\text{for some string }y\text{ on }\Omega.
\]
The auxiliary string $y$ can use an enlarged alphabet.
\end{definition}

An injective tuple $p$ records the points already pinned in the working
coordinates. In a set difference we identify a tuple with its set of entries.
Write $A_p=A_{(p)}=\prod_i\Alt(\Gamma_i\setminus p)$. Number the remaining
points of each part in their fixed order. Allow the permutations of parts
compatible with fixing $p$ pointwise, matching points of equal number,
and independently allow the swap of numbers one and two in each part
where both exist. The resulting group $Q_p$ gives
\begin{equation}\label{eq:pins-splitting}
 (S_{\mathcal P})_{(p)}=A_p\rtimes Q_p .
\end{equation}
Indeed, after matching the parts, the parity on each remaining set of size
at least two determines the swap. The discrepancy is even on each part.
This also computes the two factors. In particular $Q_p\cap A=1$.

We recall the quantity that charges a round even when the orbit under
consideration hardly shrinks. For $B\le G$ and $a\in\Omega$, let
$\lambda(B,a)$ be the maximum $r$ for which there is a chain
\[
 B\ge Y_1\ge B_1\ge Y_2\ge B_2\ge\cdots\ge Y_r\ge B_r
\]
such that for every $i$,
\[
 B_i\triangleleft Y_i,\quad Y_i/B_i\cong A_5,\quad
 a^{B_i}=a^{Y_i},\quad (Y_i)_{(a^{Y_i})}\le B_i .
\]
The last condition concerns the pointwise stabilizer of the entire orbit.
Conjugating chains shows that the value is constant for $a$ in a $B$-orbit
$O$. Put
\[
 \Lambda(B,O)=\log|O|+\lambda(B,a),\qquad a\in O .
\]
Logarithms are binary. For $B'\le B$ and a $B'$-orbit $O'\subseteq O$,
we can take $a\in O'$ and use every chain in $B'$ also in $B$. Thus
\begin{equation}\label{eq:pins-drop}
 \Lambda(B',O')\le \Lambda(B,O)-\log(|O|/|O'|).
\end{equation}
We use the bound $\lambda(B,a)\le 2\log n-1$ of
\cite[Definition~6.1 and Theorem~6.2]{A}. Lemma~\ref{lem:chainbound} gives a proof. No evaluation of $\lambda$
is required by the algorithm.

\begin{lemma}[Equivariant search]\label{lem:pins}
Suppose that $s=1$ or that every part has at least $18\log n+s$ points.
Given a giant representation, there is a deterministic procedure using
reduced canonization calls that either canonizes $x$ on $\Omega$ under $G$,
returning the full transporter coset, or produces a nonempty relation
$R_x\subseteq\Gamma^t$ with $1\le t\le18\log n$ such that
\[
 R_{x^h}=R_x^{\phi(h)}\quad(h\in G),\qquad
 R_x\text{ is not invariant under }A .
\]
The alternative taken is constant on the $G$-orbit of $x$.
There are at most $k^{O(\log n)}$ reduced calls, with
$k^{O(\log n)}$ additional work up to polynomial factors in the input size.
If $G$ is transitive on $\Omega$, then for every $a\in\Omega$ and integer
$j\ge1$ at most $k^{O(j)}$ calls have a window containing $a$ and a group
$L$ with
\begin{equation}\label{eq:pins-fine}
 \Lambda(L,a^L)>\Lambda(G,\Omega)-j .
\end{equation}
\end{lemma}

\begin{proof}
We use fixed orders on both domains and on the alphabet. Subgroups used
for subsequent choices are determined as groups, independently of the
generating lists by which they were obtained. One can use canonical
generators throughout. Each reduced canonizer makes a fixed choice of
image on each orbit of its window strings. Thus letters outside the
specified window do not affect that choice.

\subsubsection*{Reading one orbit}

Keep the pins $p$, disjoint successive read slices $U_1,\ldots,U_l$
with union $W$, and the letters $w$ already fixed on $W$. Write $B$
for the subgroup of $G$ fixing $p$ pointwise and preserving each slice
and its letters. Maintain $A_p\le\phi(B)$. Initially $p,W$ are empty
and $B=G$. When adding pins take their pointwise stabilizer in $B$.
Every element of the new alternating product has a lift in $B$ fixing
the new pins, so the inclusion is preserved. To describe $B\cap K$,
give a cell $a\in U_i$ the letter $(i,w(a))$ and give all unread cells
a fresh symbol. Inside $K$ the stabilizer of this string is exactly
$B\cap K$, since $K$ fixes all pins.

Let $z$ be the current transported string with $z|_W=w$. To read a
$B$-orbit $U\subseteq\Omega\setminus W$, set
\[
 H=\Aut_B^U(z),\qquad N=B\cap K,\qquad
 L=B\cap\phi^{-1}(Q_p).
\]
Both $N$ and $L$ give reduced calls on $U$, by the preceding encoding and
\eqref{eq:pins-splitting}. We can compute $L$ without a general subgroup
intersection. For each generator of $B$ remove the alternating factor of
its image by a lift in $B$. The resulting elements, together with $N$,
generate $L$, since projection to $Q_p$ in \eqref{eq:pins-splitting} is
a homomorphism and $\phi(B)$ contains $A_p$.

Test whether $A_p\le\phi(H)$. For each three-cycle in a generating set
of $A_p$ choose a lift $b$ in $B$. Compare the canonical images of $z$
and $z^b$ on $U$ under $N$. If they agree, take transporters $u,v\in N$
with $z^u|_U=z^{bv}|_U$. Then $bvu^{-1}$ lies in $H$ and lifts the
specified cycle. Conversely, any such lift in $H$ lies in $bN$, so the
images must agree. There are $O(k^3+1)$ reduced calls even if all
three-cycles are tested.

Failure makes $U$ an \emph{obstruction}. This outcome is invariant under
$z\mapsto z^q$ for $q\in B$ because $H$ is then conjugated by $q$ and
$\phi(B)$ normalizes $A_p$. On success let $H_0\le H$ be generated by
the lifts just obtained. Since $\phi(H_0)=A_p$ and $N\le L$, we have
\[
 B=H_0L,\qquad H=H_0(H\cap L).
\]
In particular the $B$-orbit and the $L$-orbit of $z|_U$ coincide. Canonize
on $U$ under $L$ and let $\ell\in L$ be a transporter. This call also
gives $H\cap L$. Append the slice $U$ with letters $z^\ell|_U$, move
the entire string by $\ell$, and replace $B$ by $\ell^{-1}H\ell$.
This is precisely the stabilizer prescribed by the extended record.
Its image contains $A_p$ by normality inside $(S_{\mathcal P})_{(p)}$.

For two inputs $z,z^q$ with $q\in B$, the chosen letters coincide.
If the respective transporters are $\ell,\widetilde\ell$, then
\[
 \ell^{-1}q\widetilde\ell\in\ell^{-1}H\ell.
\]
Indeed this element is in $B$ and preserves the new letters on $U$.
Consequently the new groups agree and the two full strings differ by
an element of the new group. This is the precise residual freedom on
unread cells.

\subsubsection*{A common record for a family of tuples}

Read from $\Omega$ until the first obstruction, choosing an unread orbit
of least size and breaking ties by its least cell. Recompute the orbits
after each success. If the whole window is read, the preceding comparison
proves canonicity. The final group is the full stabilizer of the output on
$\Omega$. Indeed a permutation in $G$ preserving the output preserves the
first slice, a $G$-orbit, and its letters. It therefore belongs to the
group used for the second slice. Induction gives the assertion for all
slices. Multiplying the accumulated transporter on the right by this
group gives the required coset.

Otherwise let $O$ be the obstructing orbit. Start with the singleton
family containing the empty tuple. At the start of each round we have
a nonempty $A$-invariant family $S=S(x)$ of injective tuples of one length
and a common record $(p,W,w,B,O)$, including the ordered subdivision of
$W$ into read slices. Each $\tau\in S$ has a transporter $\beta_\tau\in G$
with
\[
 \tau^{\beta_\tau}=p,\qquad
 z_\tau=x^{\beta_\tau},\qquad z_\tau|_W=w .
\]
The set $O$ is a $B$-orbit disjoint from $W$ and an obstruction for
each $z_\tau$. Under $x\mapsto x^h$ the common record is unchanged,
$S(x^h)=S(x)^{\phi(h)}$, and the transporters in the two runs satisfy
\begin{equation}\label{eq:pins-beta}
 \beta_\tau^{-1}h\widetilde\beta_{\tau^h}\in B .
\end{equation}
The initial reading gives exactly these properties. In particular the
record imposes no equality of unread letters for distinct $\tau$.

\subsubsection*{Extensions and their colors}

Extend each $\tau$ in every possible way by a point $b$ in any part and an ordered
tuple $\sigma$ of five points in one part, possibly different from the part of $b$, keeping all entries
distinct. If $s=1$ and fewer than six points remain, append all remaining
points in every order instead. We check the supply of points for $s>1$
below. The set of extensions is $A$-invariant and is transported to the
corresponding set by any input shift.

For an appended tuple $e$ put $\eta=e^{\beta_\tau}$. Send $\eta$ by
$r_0\in B$ to the lexicographically first tuple in its $B$-orbit, denoted
by $\eta_0$. To do this, minimize the next entry in its orbit under the
stabilizer of the entries already placed and transport the remaining tuple
along with it. Replace $z_\tau$ by $z_\tau^{r_0}$ and take
$B_{(\eta_0)}$ as the starting group for reading inside $O$.
By \eqref{eq:pins-beta} the two tuples to be normalized for corresponding
extensions differ by $q=\beta_\tau^{-1}h\widetilde\beta_{\tau^h}\in B$.
Thus their normalized tuples agree and
$r_0^{-1}q\widetilde r_0\in B_{(\eta_0)}$.

Start with $V=\varnothing$ inside $O$. While $O\setminus V$ is nonempty
make a selection as follows, using the current group.
\begin{itemize}
\item If the group acts transitively on $O\setminus V$, select all of it.
\item Otherwise select the union of all its orbits there of size at most
$|O|/2$. At most one orbit can be larger, so the selection is nonempty.
\end{itemize}
Read the selection by the least-orbit rule, restricting the choice of
orbits to its unread portion. Each successful step preserves the selection
setwise, since it acts by the current group, a subgroup of the group that
made the selection. On completing a selection add it to $V$ and repeat.
On failure stop immediately, retaining all successful slices, including
those in a partially read selection.

Color the full extension by its normalized pins, the ordered selections
and read slices with their normalized letters, and the stopping outcome
including the failing orbit if present. Record the transporter separately.
Writing $r\in B$ for the product of $r_0$ and all subsequent reading
moves, the new total transporter is $\beta_\tau r$. Neither $r$ nor
the actual extension is part of its color. All sets in the record are
in the common coordinates and have fixed encodings. By the reading
comparison, corresponding extensions for shifted inputs have equal
colors, and \eqref{eq:pins-beta} holds with the new transporters and
the updated group $B'$. This group is determined by the parent record
and the color.

If some color fiber is not $A$-invariant, return the fiber of the least
such color as $R_x$. We can test invariance by the generators of $A$.
When the input is shifted, each fiber is transported by $\phi(h)$,
which normalizes $A$. Hence this choice has the required covariance.

Suppose henceforth that every fiber is $A$-invariant. The exceptional
one-part rule of appending all remaining points cannot have occurred.
Indeed the new alternating product would be trivial, so the reading
would finish on $O$. Fix a parent $\tau$ and compare two orderings of
the remaining points differing by an even permutation. These extensions
have the same color. Their maps $r,r'$ in parent coordinates send
$z_\tau$ to identical letters on all of $O$ and their ordered extensions
to the same tuple. Thus $r(r')^{-1}$ preserves $z_\tau$ on $O$ and
carries the first ordering to the second. Varying the even permutation
would give every element of $A_p$ in $\phi(\Aut_B^O(z_\tau))$,
contrary to obstruction.

\subsubsection*{Which fibers can continue}

If an extension stops at an obstruction $O'$ of size at most $|O|/2$,
accept its color. Take $B'$ after all its successful reads. By
\eqref{eq:pins-drop} we have $\Lambda(B',O')\le\Lambda(B,O)-1$.

For every other color the newly read region $V$ consists of completed
selections. Indeed any failure inside a selection of small orbits occurs
on a suborbit of size at most $|O|/2$. In the transitive case the first
orbit is the entire selection, so failure there reads none of it.
Consequently $O'=O\setminus V$ is either empty or a single obstructing
$B'$-orbit.

Fix such a color. Write $b,\sigma$ for its normalized new pins and
$\Sigma$ for the set of the five entries of $\sigma$. In the common
coordinates let $w'$ denote the normalized letters on $V$. Form the group
\[
 Y=\{g\in B:b^g=b,\ \Sigma^g=\Sigma,\,
            \phi(g)|_\Sigma\in\Alt(\Sigma),\,
            V^g=V,\ (w')^g=w'\}.
\]
Let $\psi$ be its action on $\Sigma$. We claim that
\begin{equation}\label{eq:pins-surj}
 \ker\psi=B',\qquad \psi(Y)=\Alt(\Sigma).
\end{equation}
For the kernel, an element fixing the new pins and preserving the letters
on $V$ must preserve every new slice and its letters. The first slice is
an orbit of the pointwise stabilizer of the new pins in $B$, the next
an orbit of the group also preserving the first slice and its letters,
and so on. Later transporters preserve all earlier slices and their
letters. This proves inclusion in $B'$ and the reverse is immediate.

For surjectivity, fix an actual extension in the fiber. Reorder its last
five entries by any even permutation. This change is effected by an
element of $A$ fixing the parent and the extra point, so the reordered
extension has the same color. Let $r,r'$ be the maps for these two runs
from the same parent coordinates to the normalized child coordinates.
To compare letters in the two runs we need
\begin{equation}\label{eq:pins-preimage}
 V^{r^{-1}}=V^{(r')^{-1}} .
\end{equation}
Equality of the final normalized sets alone would not establish this.

Pull each computation back to the parent coordinates after each completed
selection. Initially the pulled-back group is $B_{(\eta)}$, unchanged by
the reordering. A selection is determined in these coordinates by the
remaining set and the sizes of the orbits of this group. Suppose the
common pulled-back group is $P$ and the next selection pulls back to $T$.
Every move during this selection preserves it setwise in the working
coordinates. After completing it the pulled-back group is exactly
$\Aut_P^T(z_\tau)$. To verify this, pull back each individual orbit read.
Its transported letter stabilizer pulls back to the stabilizer of its
original letters in the preceding group. Conversely an element of $P$
preserving the original letters on $T$ preserves the first such orbit,
then lies in its letter stabilizer and preserves the next orbit, and so on.
The result is independent of the order in which the orbits were read.
This proves \eqref{eq:pins-preimage} by induction over the completed
selections, since both records give the same number of selections.

It follows that $r^{-1}r'$ preserves $V$ and its letters, since the
two strings $z_\tau^r,z_\tau^{r'}$ agree there. It fixes the normalized
extra point and induces on $\Sigma$ the permutation comparing the two
orderings, up to inversion. All sixty even permutations are obtained.
This proves \eqref{eq:pins-surj} and also supplies generators of $Y$
by adjoining these maps to generators of $B'$. In particular no additional
string problem is used to construct $Y$.

Accept this color precisely if
\begin{equation}\label{eq:pins-test}
 \psi(Y_{(O')})=1 .
\end{equation}
This is a pointwise stabilizer test on an explicit group. It depends only
on the common record and the color. If $O'$ is empty the test fails by
\eqref{eq:pins-surj}. Otherwise $Y$ preserves $O'$ and $B'$ acts
transitively on it. For an accepted color and $a\in O'$ the pair
$B'\triangleleft Y$ qualifies at $a$ in the definition of $\lambda$.
Prepending the pair to a longest chain in $B'$ gives
\[
 \lambda(B',a)+1\le\lambda(B,a),\qquad
 \Lambda(B',O')\le \Lambda(B,O)-1 .
\]

\subsubsection*{A forbidden three-cycle on two parts}

Fix any one parent tuple $\tau$ and put $H=\Aut_B^O(z_\tau)$.
Since $O$ is an obstruction, $F=\phi(H)$ does not contain $A_p$.
Suppose each part has at least $s+5$ unused points.
We recall the argument of \cite[Lemma~7.2]{A} that there are two parts
$\Gamma_i,\Gamma_j$, possibly equal, and a three-cycle $c$ on unused
points in $\Gamma_i$ such that no element of $F$ agrees with $c$ on
$\Gamma_i\cup\Gamma_j$.

For $s=1$ this follows from generation by three-cycles.
Otherwise suppose every such restriction is realized. Put $N=F\cap A$,
fix $i$, and write $T_i=\Alt(\Gamma_i\setminus p)$.
For each $j\ne i$ take the subgroup of $F$ generated by one representative
for each three-cycle on the unused points of $\Gamma_i$, chosen to fix
$\Gamma_j$ pointwise. This subgroup $P$ induces $T_i$ on $\Gamma_i$.
Its intersection with $N$ has normal image in $T_i$. The image cannot
be trivial, since then $T_i$ would be a quotient of $P/(P\cap N)$.
To exclude this quotient, embed $P/(P\cap N)$ in $S_{\mathcal P}/A$.
By \eqref{eq:pins-splitting} with empty pins, the kernel of the action
on parts in $S_{\mathcal P}/A$ is abelian. Its intersection with the
embedded group must map trivially to the nonabelian simple group $T_i$.
The remaining quotient has order at most $s!$, strictly smaller than
$|T_i|\ge(s+5)!/2$.

By simplicity, $N_{(\Gamma_j)}$ therefore induces all of $T_i$.
These pointwise stabilizers are normal in $N$, because $N$ preserves
each part. The intersection of any two normal subgroups inducing $T_i$
also induces $T_i$, as it contains their commutator subgroup and
$[T_i,T_i]=T_i$. Intersecting over $j\ne i$ shows that $F$ contains
$T_i$ supported on $\Gamma_i$ alone. This holds for every $i$,
contradicting $A_p\not\le F$.

\subsubsection*{Existence of an accepted color}

Choose five unused points of $\Gamma_i$ containing the support of $c$,
and an additional unused point in $\Gamma_j$ outside these five.
Pull them back by $\beta_\tau^{-1}$ to get an extension considered by
the algorithm. This choice serves only to prove existence.

A small failure already accepts this color. Otherwise use its total
move $r\in B$ from parent to child coordinates. Transport both parts
and the forbidden cycle by $\phi(r)$, keeping their names and writing
$\Delta$ for the union of the transported parts. Now $c$ is supported
on $\Sigma$, and no element of
\[
 \phi(r^{-1}Hr)=\phi(\Aut_B^O(z_\tau^r))
\]
agrees with $c$ on $\Delta$. This follows by conjugation, since $r$
preserves $O$. The group $Y$ stabilizes each of the two parts because
it fixes $b$ and preserves the nonempty set $\Sigma$.

The image $Y^\Delta$ contains $\Alt(\Sigma)$ acting trivially off
$\Sigma$. Indeed a square in $Y$ acts evenly on the unused points of
each of the two parts outside the extended pins. Cancel these actions
by a lift in $B'$ of an element of $A_{(p,b,\sigma)}$. The resulting
action on $\Delta$ is supported on $\Sigma$. By \eqref{eq:pins-surj}
we obtain all squares of $\Alt(\Sigma)$ this way, and they generate
it since every three-cycle is a square.

Put $M=Y_{(O')}$. It is normal in $Y$ since $Y$ preserves $O'$.
If $\psi(M)\ne1$, simplicity gives $\psi(M)=\Alt(\Sigma)$.
The commutator of an element of $M^\Delta$ with an element of the
isolated $\Alt(\Sigma)$ is trivial off $\Sigma$ and restricts there to
the commutator of their restrictions. Hence by normality and perfectness,
\[
 M^\Delta\ \ge\ [M^\Delta,\Alt(\Sigma)]
       =[\Alt(\Sigma),\Alt(\Sigma)]=\Alt(\Sigma).
\]
In particular some element of $M$ realizes $c$ on $\Delta$. But $M$
preserves the letters of $z_\tau^r$ on $V$ and fixes $O'$ pointwise.
Thus $M\le r^{-1}Hr$, a contradiction. The chosen extension passes
\eqref{eq:pins-test}.

\subsubsection*{Iteration and the pointwise count}

Keep the entire fiber of the least accepted color and its common
normalized record. Its obstruction and updated group are $O'$ and $B'$.
The fiber is nonempty and $A$-invariant, and its selection commutes with
input shifts because both the color and its acceptance are invariant.
The transporter comparison for the extensions gives
\eqref{eq:pins-beta} for the next round. No choice of a distinguished
member of the retained family enters the next record.

An obstruction has size at least two, since its group fixes a singleton
and already induces the required alternating product. Thus at the start
of a round the potential is at least one. Initially it is at most
$3\log n-1$, and each accepted color decreases it by at least one.
If $i$ rounds have been accepted and another round is to start, then
$i\le3\log n-2$. At most $6i$ points have been used. In the multipart
case at least $18\log n+s-6i\ge s+5$ points therefore remain in each
part, justifying the hypothesis used above. For one part the exceptional
rule covers the case of fewer than six points. In all, at most $3\log n$
rounds occur, including the final one. The output relation has arity
at most $18\log n$.

After $i$ accepted rounds there are at most $k^{6(i+1)}$ extended tuples
to examine. For one extension all tested orbits are disjoint, including
a possible final failed orbit. The work per orbit, outside reduced calls,
is polynomial. All colors, comparisons, and tests of fibers under the
generators of $A$ can be handled in time polynomial in the input and
the number of extended tuples. This proves the total bounds.

Finally suppose $G$ is transitive on $\Omega$. In round $i+1$ every call
is made inside the common parent obstruction $O$ with a subgroup $L$
of the common parent $B$. In particular for a cell $a$ in the call,
\[
 \Lambda(L,a^L)\le\Lambda(B,O)\le\Lambda(G,\Omega)-i .
\]
The inequality uses the cells in the working coordinates of the calls.
No sum over possible preimages of $a$ is required. For each extension
at most one tested orbit contains $a$, and it costs $O(k^3+1)$ calls.
Only rounds with $i<j$ can contribute to \eqref{eq:pins-fine}. Adding
the initial reading gives a bound of
\[
 O(k^3+1)\left(1+\sum_{i=0}^{j-1} k^{6(i+1)}\right)=k^{O(j)} ,
\]
as claimed.
\end{proof}

\section{From a covariant relation to one coset}\label{sec:deduction}

\begin{definition}\label{def:configuration}
A \emph{coherent configuration of arity \(w\)} on \(V\) assigns colors
\(\chi(a)\) to all tuples \(a\) over \(V\) of lengths at most \(w\).
We use the convention of \cite[\S5]{A}. Two tuples with the same color
have the same length and equality pattern. Selecting the same list of
coordinates from each, allowing repetitions and any output length at
most \(w\), gives tuples of the same color. Finally, for \(|a|<w\)
and each color \(c\), the number
\[
 \bigl|\{v\in V:\chi(a,v)=c\}\bigr|
\]
depends only on \(c\) and \(\chi(a)\). A subset is \(h\)-homogeneous
if for each length through \(h\) all its injective tuples of that
length have one color. Homogeneity means \(1\)-homogeneity.

A \emph{configuration query on \(m\) points} takes a homogeneous but
not \(6\)-homogeneous configuration of arity seven on \(m\) points.
It returns a canonical colored table on \([m]\) and the full coset
of bijections taking the given table to that table. The colors are
fixed names. For a query, rank the colors present in increasing order,
apply the procedure to these ranks, and restore the names before
comparing tables. Thus the size of a query is polynomial in \(m\).
\end{definition}

The relation supplied by Lemma~\ref{lem:pins} is a structure on the
letters of a quotient. Its natural relabelings include permutations
that need not lift to the original group. We first choose a target
under this larger group and then adjust it so that some labeling
lifts. The adjustment will depend only on the input orbit.

\begin{lemma}\label{lem:deduction}
Use the notation of Section~\ref{sec:pins}. Let
\(\phi\colon G\to S_{\mathcal P}\) be a giant representation on
\(k\) letters in \(s\) parts, with kernel \(K\). Suppose either
\(s=1\), or
\[
 k\ge (180\log n)^8
 \quad\text{and}\quad
 |\Delta|\ge k^{3/4}\quad(\Delta\in\mathcal P).
\]
On a \(G\)-invariant window the procedure either finishes canonization
or supplies a nonempty coset \(C_G(x)=Bg_0\) in \(G\) such that
\[
 K\le B<G,\qquad C_G(x^h)=h^{-1}C_G(x)\quad(h\in G).
\]
It makes precisely the reduced calls of Lemma~\ref{lem:pins}, including
its bound at each cell in the transitive case. It uses at most \(s\)
configuration queries, each on a part size, and, when \(s>1\), at most
one further string canonization on \(4s^2\) cells under a group of
thickness at most \(\max\{s,4\}\). The remaining work is
\(k^{O(\log n)}\) up to polynomial factors in the input length.
\end{lemma}

\begin{proof}
For \(s>1\) we have \(s\le k^{1/4}\) and
\(18\log n+s\le k^{1/8}+k^{1/4}\le k^{3/4}\).
Apply Lemma~\ref{lem:pins}. If it finishes, there is nothing to do.
Otherwise write \(\Gamma\) for the letters, \(A\) for the product
of the alternating groups on the parts, and \(R=R_x\subseteq\Gamma^t\)
for its output, where \(1\le t\le18\log n\). In particular \(A\)
does not preserve \(R\).

\paragraph{A target in the full partition group.}
We construct a coset \(C(R)\subseteq S_{\mathcal P}\) with
\[
 C(R^\rho)=\rho^{-1}C(R)\quad(\rho\in S_{\mathcal P}),
 \qquad A\not\le C(R)C(R)^{-1}.
\]
The subgroup in this formula is the source group of the coset.
The structural alternatives below are those of \cite[\S10]{A}.
We make the choice of what to label and the choice of its target
invariant under input relabelings.

Use Weisfeiler--Leman refinement~\cite{WL68,IL90} on the disjoint union of
\(\Gamma\) and \(\mathcal P\), with the two sorts, membership,
and \(R\), in dimension
\[
 w=45t+\lceil c_0\log k\rceil ,
\]
for a sufficiently large absolute constant \(c_0\) as in
Lemma~\ref{lem:basecheck}. Use the ordered ranks of refinement
signatures as color names at each step. The resulting coherent
configuration \(\chi\) respects the input relations and has identical
colors on corresponding tuples of isomorphic inputs. Here are details of the refinement in the convention of \cite[\S5]{A}. Initialize each tuple with its equality pattern, sorts and all input facts on its entries. In every round retain the old color, record the old colors of all coordinate selections and, below length \(w\), the histogram of old colors after adjoining one point. Sort these signatures jointly by length and contents. Stop at the first round with unchanged partition. Stability gives precisely the projection and counting properties in Definition~\ref{def:configuration}. There are at most \((k+s)^{O(w)}\) tuples and rounds. The \(w^{O(w)}\) coordinate lists per tuple fit the same bound because the pins are distinct, \(t\le k\), and \(w=O(k)\). Thus the total time is \(k^{O(w)}\).

For each part \(\Delta\), restriction to \(\Delta\) again gives a
coherent configuration. Indeed the color of a pair of letters
determines whether they share a part, by counting extensions by
a part incident to both. In an extension of a nonempty tuple over
\(\Delta\), the color therefore tells whether the new letter belongs
to \(\Delta\). Restricting the extension counts to that part preserves
coherence. The empty tuple imposes no further comparison.

Let \(h\) be the minimum, over parts, of the largest homogeneity
through \(40t\). Suppose first that \(h=40t\). For one part,
homogeneity through \(t\) would make \(R\) a union of equality
patterns, an impossibility. For more than one part,
\(k\ge(10t)^8\), so Lemma~\ref{lem:arraycheck}
\cite[Theorem~9.1]{A} applies. Relate a letter
\(a\) to \(b\) if \(b\) is the unique letter of its part with
color \(\chi(a,b)\) over \(a\). The lemma gives an equivalence
relation whose restriction between two parts is either empty or
a bijection. If it were equality, \(A\) would preserve all colors
on \(\Gamma^t\), hence \(R\). Consequently the relation gives
rectangular arrays with parts as rows and equivalence classes as
columns, at least one array having two or more rows.

For each row size, order the target parts of that size once and for
all. Allocate consecutive groups of rows to the arrays in increasing
order of their row counts. Align the columns by the fixed orders
inside the target parts. Take all bijections carrying the arrays to
this standard arrangement. They form a coset, generated on the
target side by row and column permutations within arrays and swaps
of equal arrays. The source group cannot contain \(A\), since a
three-cycle in one of two matched rows breaks their matching.
The construction of the relation and all choices of target shapes
give the stated covariance.

Now suppose \(h<40t\). Among the parts attaining \(h\), retain all
those of the smallest size \(b\). On each retained part canonize the
restriction to tuples of lengths at most
\[
 \ell =
 \begin{cases}
  1 & h=0,\\
  7 & 1\le h\le5,\\
  w & h\ge6 .
 \end{cases}
\]
For \(h=0\) sort the point colors, allowing all permutations within
ties. In the middle range the restriction is homogeneous and fails
\(6\)-homogeneity, so use one configuration query for this part.
In the last range a \emph{base} is a tuple \(u\) of length less than
\(w\) such that the colors \(\chi(u,a)\) distinguish all \(a\)
in the part. The restriction is \(h\)-homogeneous and fails
\((h+1)\)-homogeneity, and \(w\ge h+c_0\log b\).
By Lemma~\ref{lem:basecheck} \cite[Theorem~8.1]{A} a base exists.
Enumerate all shortest bases. For each, sorting the distinct
colors \(\chi(u,a)\) labels the points by \([b]\). Minimize the
full transported restriction over these labelings. Isomorphisms
carry shortest bases to shortest bases with the same induced orders.
In particular all automorphisms carry a minimizing labeling to
another enumerated minimizer, so the tied maps give the entire
labeling coset. Enumerating and comparing these tables costs \(k^{O(w)}\).

Each retained restriction loses some alternating symmetry.
When \(h\le5\) we have \(b\ge8\ge h+3\), and when \(s>1\)
the size assumption likewise gives \(b\ge h+3\).
In either case \(\Alt(\Delta)\) is transitive on the injective
\((h+1)\)-tuples whose colors fail to agree. In the remaining case
the sole part is \(\Gamma\) and the restriction records all of \(R\).

Take the least of the canonical tables obtained, comparing original
color names. Let \(I\) consist of all retained parts attaining that
table. Map them in all orders to the first \(|I|\) target parts of
size \(b\), using their computed labeling cosets to put the chosen
table on each. Permit every size-compatible bijection on the remaining
parts and arbitrary bijections within them. This gives one coset.
On the target side it is generated by the within-part automorphisms,
swaps of identical copies and all partition-preserving permutations
on the unused parts. Its source group misses some element of \(A\)
by the preceding paragraph. Under a relabeling, \(I\) moves with the
input, the table stays fixed and the individual labeling cosets
transform by precomposition with the inverse relabeling. This proves
both assertions about \(C(R)\).

\paragraph{Making the target accessible.}
Write \(C=C(R_x)\) and let \(\pi\) be the quotient map by \(A\).
By the splitting in \cite[\S7]{A}, the quotient acts faithfully on
\(2s\) letters inside \(S_2\wr S_s\). Write
\[
 P=\pi(\phi(G)),\qquad \pi(C)=cQ
\]
with \(Q\) the target subgroup. A change \(x\mapsto x^h\) translates
\(C\) on the left by \(\phi(h)^{-1}\). Thus \(Q\) and the double
coset \(PcQ\) are unchanged. The projected target \(cQ\) itself
may miss \(P\).

On the square of the \(2s\) letters use the binary indicator of
the graph \(\{(i,i^c):i\in[2s]\}\). For the right action
\[
 (i,j)^{(g,q)}=(i^g,j^q),\qquad (g,q)\in P\times Q ,
\]
a transported graph represents \(g^{-1}cq\). Canonization under this
product gives a permutation \(u\) independent of the choice of \(c\)
in \(cQ\) and of the input shift, together with a transporter
\((g,q)\) such that \(u=g^{-1}cq\). Both factors are subgroups of
\(S_2\wr S_s\), so the thickness of the product is at most
\(\max\{s,4\}\). When \(s=1\) enumeration in \(S_2\) suffices.

Since \(cQ=guQ\) and \(g\in P\), we obtain
\[
 (cQ)u^{-1}\cap P=g\bigl(uQu^{-1}\cap P\bigr).
\]
The group in parentheses is the first projection of the stabilizer
of the target graph, since \(a^{-1}ub=u\) is equivalent to
\(a=ubu^{-1}\). Conjugating the returned source stabilizer by the
transporter gives this target stabilizer.

Choose a fixed lift \(\sigma\in S_{\mathcal P}\) of \(u^{-1}\).
The preceding intersection is nonempty and its preimage inside
\(C\sigma\) equals \(C\sigma\cap\phi(G)\), since
\(\pi^{-1}(P)=\phi(G)\). Explicitly, lift its representative inside
\(C\sigma\), lift generators of its target subgroup in the target
subgroup of \(C\sigma\), and include the kernel of that last map.
The same operation through \(\phi\) yields the coset
\[
 C_G(x)=\phi^{-1}\bigl(C(R_x)\sigma\cap\phi(G)\bigr).
\]
The lift \(\sigma\) is unchanged by any input shift, giving the
claimed covariance. The source subgroup contains \(K\) and its
image lies in \(CC^{-1}\). As \(\phi(G)\) contains \(A\) but
\(CC^{-1}\) does not, the source subgroup is proper.

All lifts after the graph call use permutation image and kernel
operations. Finally \(2^k\le |A|\le |G|\le n!\) because each part
has size at least eight. Hence \(\log k=O(\log n)\), so the work
\(k^{O(w)}\) fits the claimed bound. No further call on a reduced
window was made.
\end{proof}

\section{Recursion on the rows of an array}\label{sec:row}

The rows will carry a group with restricted composition factors. The columns can be permuted even when all rows have been fixed. We first specify the freedom required in that kernel.

Let \(U\) be the rows. For each type \(i\) let \(C_i\) be its columns, each with \(b_i\ge1\) positions, and let \(\Theta_i\le S_{b_i}\). Put
\[
 Z=\coprod_i C_i\times[b_i],\qquad
 J_0=\prod_i\bigl(\Theta_i\wr\Sym(C_i)\bigr).
\]
In this imprimitive action there is an independent choice of a position permutation for each source column. Let \(G\le\Sym(U)\times J_0\), with row kernel \(J\) identified with a subgroup of \(J_0\). Assume that
\begin{equation}\label{eq:history}
 J=\{q\in J_0:y^{(1,q)}=y\}
 \quad\text{for some array }y\text{ on }U\times Z.
\end{equation}
Call \(y\) a history. It need not be available as input. On a \(G\)-invariant window of cells the actual letters are subject to a different requirement. For each row and each column there is at most one position with a nonblank letter.

\begin{theorem}[Row reduction]\label{thm:row}
Suppose \(G^U\in\Gd\) and the hypotheses just stated hold. Set \(n\ge 2\) at least the number of cells and the sum of the two action degrees. One can canonize the window and compute the full transporter coset with at most \(n^{O(\log d)}\) configuration queries, each on at most \(\theta(G^U)\) points and at most \(n\) points. Apart from answering them, the time is \(n^{O(\log d)}\) times a polynomial in the input length.
\end{theorem}

\begin{proof}
Empty windows are immediate. For ordinary strings take a single column with one position. We describe a common recursion, prove its cost up to calls on one row, and solve these first for strings and then for arrays. We may use \(d\ge6\) in estimates. The procedure itself does not test the composition bound.

\paragraph{Transitive calls.}

Read successive group orbits of cells in a fixed order by Lemma~\ref{lem:choices}(i), recomputing the orbits after each change of group. A transitive call on \(O\) projects to a transitive set \(B\subseteq U\). Retain a chain of invariant partitions of \(B\), including the indiscrete and discrete partitions, initially just these two. At passage to a suborbit intersect all blocks with its row set, dropping empty blocks and duplicate partitions. All shifts below belong to the parent group, hence preserve its chain.

Stop if \(|B|=1\). Otherwise start with the coarsest retained partition having at least two blocks. Coarsen it as far as possible subject to invariance and having at least two blocks. Insert the intermediate partitions into the chain. To find a coarsening, try identifying each pair of blocks and closing the equivalence relation under the generators. Any proper invariant coarsening contains one so obtained. The resulting action \(P\) on the \(m\ge2\) blocks is primitive. Write \(K\) for the kernel on these blocks in the full group of the current call.

\begin{enumerate}[label=(\arabic*)]
\item If Lemma~\ref{lem:recognize} finds no presentation \eqref{eq:cameron}, use Lemma~\ref{lem:choices}(ii) with \(K\). The index is \(m^{O(\log d)}\).
\item In \eqref{eq:cameron} with \(r\ge2\), use the kernel of the action on the \(r\) coordinates. Its index is at most \(d^{r-1}\) by the order bound on that image. Before splitting into suborbits, insert the \(r-1\) partitions of the blocks according to the first \(1,\ldots,r-1\) coordinates, pulled back to \(B\). These partitions are invariant under the new group.
\item With \(r=1\), the action on the \(k\) letters gives a giant representation with one part and kernel \(K\), since the subset action is faithful. Here
\[
 k\le\theta(G^U),\qquad k\le d,\qquad k\le m .
\]
Use Lemma~\ref{lem:deduction}. In every reduced call under \(L\), first descend to \(L\cap K\) by subgroup trials of index at most two. If the lemma yields a preliminary coset \(Fg_0\), make the single continuation under \(g_0^{-1}Fg_0\) prescribed by Lemma~\ref{lem:choices}(iii). Its action on the \(m\) blocks is strictly smaller since \(K\le F<G\). No auxiliary string call for several parts occurs here.
\end{enumerate}

Every use of a recursive canonizer in a comparison has the same fixed domain, group, window and inherited partition chain for the two strings being compared. In particular the tests with the group \(N\) in Lemma~\ref{lem:pins} use the same chain before any input-dependent refinement. For a continuation, the group on the target is fixed by covariance, and the shift preserves the inherited partitions. These facts allow induction with the chain as an auxiliary input. The bound below proves that this recursion is well founded.

These operations preserve \eqref{eq:history}. Indeed, passing to a subgroup containing \(J\) leaves the kernel unchanged. Stabilizing the letters of an invariant window appends to the history those letters extended by a new symbol elsewhere. Conjugation by a row and column map transports the history. In case (3), \(J\le K\), so \(L\cap J\) is the stabilizer in \(J\) of the string witnessing the reduced-call condition. Append that string in the same way. The added strings need no sparsity. The actual recursive inputs are restrictions of shifts of the original array, so the condition on nonblank letters persists.

\paragraph{Counting the calls.}

We make explicit the two parts of the potential from \cite[\S\S11,13]{A}. With \(\ell+1\) distinct partitions of the row set \(B\), use
\[
  \delta=\log|B|-\ell,\qquad
  \Psi=\Lambda(G,O)+\delta .
\]
In particular \(\Lambda\) uses the entire cell orbit and the current group on its full domain. For successive partitions let \(a\) be the number of finer blocks in one coarser block. Transitivity makes this constant. Thus \(\delta=\sum_a(\log a-1)\), summed with repetitions over the steps. On restriction to a suborbit each ratio can only decrease. Ratios becoming one disappear. Inserting a partition decreases \(\delta\) by one. Consequently \(0\le\Psi\le4\log n\), and \(\Psi\) never increases by \eqref{eq:pins-drop}. Evaluate a call at entry, before any coarsening.

Fix a cell of \(O\). Count the tree of transitive calls containing this cell in the fixed coordinates. Each invocation of the orbit-reading procedure gives at most one such child since previously read orbits are removed. The fibers over the rows have equal size, so restriction to a single one of the \(m\) blocks shrinks the cell orbit by a factor at least \(m\). Thus case (1) and the reduced children of case (3) drop at least \(\log m\). Case (2) drops at least \(r-1\) by insertion, even if later restrictions collapse some levels. For each integer \(j\ge2\), at most \(d^{O(j)}\) children drop less than \(j\). This follows from the two indices above and, in case (3), from \eqref{eq:pins-fine} before descent to \(L\cap K\), followed by monotonicity and the factor two.

Only the single continuation can drop less than one. Follow a path of such edges. Each child retains more than half the cells of its immediate parent. The block partition at the first step therefore remains nontrivial throughout. Indeed at any step its surviving blocks meet the transitive orbit in equal numbers of cells, so at least two survive at the next step. This partition stays in the chain on restriction. Each later chosen partition is coarser than or equal to that restriction. The current group acts on the original blocks as a subgroup of the first group. The kernel of this action is contained in the kernel on the coarser blocks used at the current step, which is retained by the continuation. The image on the original blocks thus decreases strictly, even if some of these blocks no longer meet the window. The initial order is at most \(k!\le d!\). The path contains at most \(1+\log(d!)\) nodes.

Choose \(D=d^{O(1)}\ge 4\) bounding this length and giving at most \(D^j\) children of drop less than \(j\) for all \(j\ge2\). For potential below an integer \(i\ge1\), induction bounds the tree at the cell by \(D^{5i}\). Indeed, counting the path just described and grouping other children by the integer part of their drop gives
\[
 D+D\sum_{j=1}^{i-1}D^{j+1}D^{5(i-j)}\le D^{5i},
\]
by summing the geometric series. This also proves termination. Summing over cells counts every nonempty node. Local work, empty calls and queries per node cost at most \(n^{O(\log d)}\), since \(k^{O(\log n)}=n^{O(\log k)}\). Use ranked letters and compressed generators internally, keeping the names for decoding. All degrees stay bounded by \(n\), and input processing carries only polynomial overhead.

\paragraph{One row.}

For ordinary strings the terminal cell is fixed. This proves the ordinary string version with configuration queries. We now use it once at each terminal array call.

The remaining row is fixed, and its window identifies with a \(G\)-invariant subset of \(Z\). In each type, regard the history of a column as a list of position data over all rows. Two columns belong to the same class if these data are equivalent under \(\Theta_i\). By \eqref{eq:history}, \(J\) permits every permutation within each class, together with any independent choices of compatible position maps between the matched columns. In particular the classes are computable as column orbits of \(J\).

Let \(\mathcal T\) be the set of \(J\)-orbits of positions in the window. Every \(T\in\mathcal T\) meets every column in its class. Within a column it meets, the intersection is one orbit of that column's setwise stabilizer in \(J\). Attach to \(T\) the histogram of its nonblank letters. We claim this string on \(\mathcal T\) completely determines the \(J\)-orbit of the row.

Give each marked column the pair \((T,\text{letter})\) of its unique mark. Match equal pairs within a class and then match the unmarked columns. For each matched pair of marked columns, find an element of \(J\) realizing the prescribed move of positions by an orbit search. For an unmarked pair it suffices to transport the column. Splice the resulting maps by restricting each one to its entire source column, including all positions outside the window. Independence proves that their union is in \(J\). Conversely the histograms are invariant under \(J\). A fixed placement realizing a feasible string is obtained by assigning its sorted pairs to successive columns of each class and choosing the first available position in the prescribed orbit in each column.

The stabilizer in \(J\) of a placement is equally explicit. Restrict each column stabilizer to that column, fixing the mark if present, and extend by the identity elsewhere. Add lifts of transpositions of equal pairs, including unmarked columns, by the splicing construction. These generate the kernel on columns and the entire permissible image on columns.

Since \(J\triangleleft G\), \(G\) acts on \(\mathcal T\) through its row image. Canonize the histogram string by the ordinary string reduction. Lift a transporter and then correct by \(J\) to the fixed placement. Take the full preimage of the target histogram stabilizer, including the action kernel. Correct each generator on the right by an element of \(J\) to preserve the placement and add the placement stabilizer in \(J\). The result generates the full target stabilizer, since it gives the required image modulo \(J\) and the full intersection with \(J\). This proves canonicity and recovers all maps. The ordinary call uses at most \(|Z|\) points and cannot increase the thickness. Its cost is charged once per terminal. This completes the induction and the proof.
\end{proof}

\begin{corollary}\label{cor:matrix}
The row reduction applies to arbitrary matrices with a Young subgroup as row kernel, that is, with a product of full symmetric groups on disjoint classes of columns.
\end{corollary}
\begin{proof}
Use one type with a single position per column. A history assigning a distinct color to each class has precisely that stabilizer. For empty row sets the window is empty.
\end{proof}

\begin{remark}
The sparsity in the one-row argument matters. With two interchangeable columns each having two interchangeable positions, two identical marks in the first column and none in the second give the same histogram as one in each. No column and position permutation relates these placements.
\end{remark}

\section{Halving the point set of a configuration query}\label{sec:halving}

\begin{theorem}\label{thm:config}
A configuration query on \(m\) points in the sense of
Definition~\ref{def:configuration} can be answered deterministically
in time \(m^{O(\log m)}\), with polynomial overhead for reading
the original color names.
\end{theorem}

A reduction to \(m^{O(\log m)}\) queries on half as many points
would lose a logarithm in the exponent upon iteration.
We will need a polynomial bound on the number of queries above
\(m^{3/4}\). The strategy of \cite[\S12]{A} singles out all large
alternating actions before using the row recursion. In the
canonization problem the key is to maintain a single target group
through this part of the argument.

\paragraph{A shorter proof using general canonization.}
If one imports \cite[Theorem 2]{Liston}, encode a configuration on \(m\) points as a string on \([m]^7\), giving each tuple the ordered list of the colors of all its prefixes. A shorter tuple extends to a seven-tuple, so the original table can be recovered. The diagonal action of \(S_m\) is faithful on constant tuples. The general string theorem gives the image and full transporter in time \((m^7)^{O(\log(m^7))}=m^{O(\log m)}\), and restriction to constant tuples gives all the point maps. An arbitrary initial numbering of the points changes the string by the diagonal group. This proves Theorem~\ref{thm:config} using that result. The degree in this application is polynomial in the query size, which is why the general bound suffices here.

We give a second proof below using the preceding reductions. It avoids dependence on the general canonization theorem and gives a separate estimate for the number of large calls.

\subsection{Simultaneous large alternating actions}

Here is the structural input of \cite[Lemma~12.2]{A}, with its
construction recalled to specify the choices made in a canonical
frame. Throughout this section \(m\) is above a sufficiently large
absolute threshold unless we specify a base case. For definiteness one may use \(m\ge2^{512}\) for the reductions and exhaustively label smaller inputs. In particular \((180\log(4m^8))^8\le m^{3/4}\) in this range by comparison at the endpoint and monotonicity of the ratio.

\begin{lemma}\label{lem:large-actions}
Given \(H\le\Sym(D)\) with \(|D|\le m\), one can in polynomial
time certify \(\theta(H)\le m^{3/4}\) or find a giant
representation of \(H\) on at most \(m\) letters with all part
sizes greater than \(m^{3/4}\) and kernel of thickness at most
\(m^{3/4}\). All choices can depend just on \(H\) and the ordered
domain.
\end{lemma}

\begin{proof}
For each orbit choose a maximal chain of invariant partitions, using
ordinary block algorithms with fixed orders. The blocks form a forest
ordered by inclusion, with points as leaves. At an internal block
\(\beta\), the setwise stabilizer induces a primitive group on the
children. Indeed an intermediate block system there would transport
to one at every translate of \(\beta\) and yield an intermediate
invariant partition. Call \(\beta\) large if this primitive group
contains the alternating group on its children and has degree
greater than \(m^{3/4}\). This is testable by group order or
membership. At all other internal blocks the induced group has
thickness at most \(m^{3/4}\), as follows. For a small degree this follows by the order of an alternating section. For a primitive group of degree \(l\le m\) missing \(A_l\), the bound is \(O(\sqrt m)\) by \cite[\S5]{A}. Indeed outside the subset product actions the order is at most \(l^{O(\log l)}\) by \cite{Mar02}, giving thickness \(O(1+\log^2 l)\) by order alone. In the subset product case the thickness is at most \(\max(k,r,4)\) by the wreath product. Either \(r\ge2\) or \(j\ge2\), whence \(k=O(\sqrt l)\) and \(r\le\log l\).

Let \(\Gamma^*\) be the set of children of the large blocks,
partitioned into their sibling sets \(\mathcal P^*\).
No large block can contain another large block strictly.
Otherwise each child of the upper one would contain more than
\(m^{3/4}\) leaves by transitivity on the children, giving more
than \(m^{3/2}\) leaves. Thus \(|\Gamma^*|\le m\) and
\(|\mathcal P^*|<m^{1/4}\). The kernel \(K^*\) on \(\Gamma^*\)
has thickness at most \(m^{3/4}\). To see this, successively fix
the levels of the forest pointwise in \(K^*\). Each factor acts
faithfully on the children of already fixed blocks and embeds
in a product of the corresponding local groups. Its projections
at large blocks are trivial. The thickness bound follows by
extensions. This proves the first outcome if \(\Gamma^*\) is empty.

Write \(H^*\) for the image on \(\Gamma^*\) and put
\[
 N=H^*\cap\prod_{\Delta\in\mathcal P^*}\Alt(\Delta).
\]
The action on parts together with the parities in fixed part
coordinates computes \(N\) as a kernel, and \(H^*/N\) embeds in
\(S_2\wr S_{|\mathcal P^*|}\). In particular its thickness is at
most \(m^{1/4}\). On a part \(\Delta\) the group induced by the
setwise stabilizer contains \(\Alt(\Delta)\). Its normal subgroup
induced by \(N\) lies inside \(\Alt(\Delta)\), hence is either
trivial or the whole alternating group. Triviality would exhibit
that alternating group as a section of \(H^*/N\), an impossibility.
Consequently \(N\) projects onto each alternating group.

Identify letters with equal point stabilizers in \(N\).
This is an \(H^*\)-invariant identification, injective on each
part. If two letters are identified then their parts have the
same action kernel in \(N\), by taking the core of the common
point stabilizer. Conversely two parts with the same kernel
induce isomorphic alternating quotients of the same degree.
Since the degrees are at least eight, the isomorphism is induced
by a bijection of the letters, by the automorphism theorem for
alternating groups used in \cite[Lemma~12.2]{A}. The parts are
therefore matched bijectively by the identification. Denote the
resulting letters and parts by \(\Gamma,\mathcal P\).

The following argument is the simple-factor case of the subdirect product lemma of Scott~\cite{Sco80}. The action kernels of \(N\) on the remaining parts are distinct
maximal normal subgroups. For a fixed part \(\Delta\), each of
the other kernels projects onto \(\Alt(\Delta)\). Their intersection
does too, since it contains an iterated commutator of those kernels
and \(\Alt(\Delta)\) is perfect. For a single part use surjectivity
directly. Thus the image of \(N\) contains the full product of the
alternating groups. Its action on \(\Gamma\) is faithful because
no two letters in a part were identified. The kernel on \(\Gamma\)
in \(H^*\) consequently embeds in \(H^*/N\). Its preimage in
\(H\) has thickness at most \(m^{3/4}\) by the bound on \(K^*\).
All identifications require only comparisons of point stabilizers.
\end{proof}

\subsection{A table with few large queries}

\begin{proposition}\label{prop:large-tables}
Let \(D,Z\) be nonempty with \(|D|,|Z|\le m\), and
\(G\le\Sym(D)\times\Sym(Z)\) act coordinatewise on \(D^7\times Z\).
Suppose the kernel on \(D\) is a Young subgroup on \(Z\), that is,
the product of the full symmetric groups on its orbits. A table on
these cells can be canonized under \(G\), with its full transporter
coset, in \(m^{O(\log m)}\) work and queries. All configuration
queries have at most \(\theta(G^D)\) points and at most \(m^3\)
of them have more than \(m^{3/4}\) points.
\end{proposition}

\begin{proof}
Set \(U=D^7\). The row action has image isomorphic to \(G^D\),
as one sees on constant tuples. In this proof the general row
reduction of Theorem~\ref{thm:row} in Section~\ref{sec:row}
uses a degree parameter at least the row degree, and we count
queries separately from the work of answering them.

Apply Lemma~\ref{lem:large-actions} to the current image on \(D\).
On a certificate of small thickness finish by the row reduction,
which then makes only queries on at most \(m^{3/4}\) points.
Otherwise compose the giant representation with projection to
\(G^D\) and denote the composite by \(\phi\), its kernel by \(K\),
and the column kernel by \(J\). Then \(J\le K\).
There are \(s<m^{1/4}\) parts on \(k\le m\) letters. Each size
exceeds \(m^{3/4}\) and is at most the current row thickness,
since the corresponding alternating group is a section.
With \(n=4m^8\) the inequality
\(m^{3/4}\ge (180\log n)^8\) holds for sufficiently large \(m\).
Thus Lemma~\ref{lem:deduction} applies.

For every reduced group \(L\) we have
\[
 (L\cap K)^D\le K^D,\qquad
 L^D/(L\cap K)^D\cong\phi(L)\ \lhook\joinrel\longrightarrow\
 S_2\wr S_s .
\]
Indeed \(\phi\) factors through the row action and \(\phi(L)\)
intersects the alternating product trivially. Both terms in the
extension have thickness at most \(m^{3/4}\). Moreover its column
kernel \(L\cap J\) is Young. The reduced-call property says that
\(L\cap K\) stabilizes a specified string in \(K\), with the full
stabilizer taken there. Restricting to \(J\) simply splits each
column orbit according to the entire column of that string, using
a fresh symbol outside its domain. Consequently the row reduction
on each reduced call needs only queries of size at most \(m^{3/4}\).
The auxiliary graph call is an ordinary string call with group of
thickness at most \(\max\{s,4\}\), and the same conclusion holds.

The only potentially larger queries are the at most \(s\) direct
part queries. On a proper continuation \(Bg_0\), apply \(g_0\)
to the table and replace \(G\) by \(g_0^{-1}Bg_0\). This contains
\(K\) by normality, so the column kernel is unchanged while the row
image decreases strictly. Covariance of the coset ensures that the
next group is identical for all shifted inputs and that the shifted
tables are in one orbit under it. The output coset is pulled back by
composing the accumulated transporters. The row thickness never
increases. There are at most \(1+\log(m!)\) stages, each with
\(m^{O(\log m)}\) work and calls. In a stage with a giant
representation the current row thickness already exceeds \(m^{3/4}\),
so even the smaller calls respect the initial thickness ceiling.
Finally \((1+\log(m!))m^{1/4}\le m^3\) for large \(m\).
\end{proof}

\subsection{Canonical targets after at most five pins}

\begin{proof}[Proof of Theorem~\ref{thm:config}]
Let \(\chi\) be the given configuration on \(V\), with \(|V|=m\).
For bounded \(m\) try every labeling. Otherwise let \(h\) be maximal
such that \(\chi\) is \(h\)-homogeneous. We have \(1\le h\le5\).
Try every ordered injective \(h\)-tuple \((u,v)\), where \(v\) is
its last entry. A trial places the tuple in the first \(h\) target
slots in order. We will restrict the remaining placements by
canonicalizing some data over these pins as in \cite[Theorem~12.1]{A}.

Write \(V'=V\setminus\{u_1,\ldots,u_{h-1}\}\). On \(V'\) consider
the coloring \(z\mapsto\chi(u,z)\) of tuples of length at most
\(7-(h-1)\ge3\). It is coherent, since the extension colors tell
which new entries coincide with an entry of \(u\). All points
have one color by \(h\)-homogeneity. At least two colors occur
on ordered pairs of distinct points. Indeed take two different
colors on injective \((h+1)\)-tuples. By summing extension counts
twice, the number of occurrences of each over a given prefix
of length \(h-1\) depends only on its color. All injective such
prefixes have the same color, so both occur over \(u\).

Each off-diagonal color defines a digraph of constant out-degree
by coherence. Reversal sends each color to a unique color, so
in-degrees are also constant. Counting arcs gives equality of
these two constants for a given color. Call this number its degree.
The following choices fix standard intervals in the target order.
Within each choice take any initial placement and keep the indicated
residual group acting on the target, fixing all \(h\) pins.

\paragraph{Small color degrees.}
If every degree is at most \(m/2\), sort the other points by
their pair color from \(v\). Allow the full symmetric group in
each of the resulting intervals. The product has thickness at
most \(m/2\).

\paragraph{A dominant color.}
Otherwise exactly one color has degree greater than \(m/2\).
Reversal has to preserve it. Its complement off the diagonal
is an undirected regular graph \(X\) on \(V'\) of degree
\[
 1\le a=|V'|-1-\text{degree of the dominant color}<m/2-1 .
\]
Any two distinct nonadjacent points have the same number of
common neighbors in \(X\), since they have the dominant color
and the two incidences are read from the color of a triple.

If this number is zero, each connected component is a clique.
In fact the first three vertices of a shortest path of length
at least two would contradict the zero count. All cliques have
size \(a+1\). Place the clique of \(v\) first with \(v\) fixed,
and place the others in consecutive blocks. Allow permutations
within blocks fixing \(v\) and permutations of the other blocks.
Both the block size and the number of blocks are at most \(m/2\),
so this group has thickness at most \(m/2\).

If the number is positive, put \(D=N_X(v)\) and
\(Z=V'\setminus(D\cup\{v\})\) in standard intervals. Regard
incidence between them as a table on \(D^7\times Z\) by using
only the last \(D\)-coordinate. Apply Proposition~\ref{prop:large-tables}
with \(\Sym(D)\times\Sym(Z)\). Its queries have size at most
\(\max\{a,4\}\le m/2\). Apply the resulting transporter to the
whole configuration and retain the stabilizer of the \emph{target}
incidence. Its projection on \(D\) has thickness at most
\(\max\{a,4\}\). Its kernel on \(D\) freely permutes vertices of
\(Z\) with identical neighborhoods in \(D\). Every such neighborhood
is nonempty by the common-neighbor condition for \(v\) and the
vertex of \(Z\). All vertices in an equal-neighborhood class are
therefore adjacent to one fixed point of degree \(a\), so the
class has size at most \(a\). The extension bound gives thickness
at most \(m/2\) for the entire target group.

\paragraph{Completing and comparing trials.}
In every case apply Proposition~\ref{prop:large-tables} once more,
now on all \(m\) points with a singleton column set and with the
residual group just obtained. The letter at a seven-tuple is the
list of colors of all its initial segments, including the tuple
itself. This encoding is equivariant and recovers all colors since
every shorter tuple extends to length seven.

For corresponding pin tuples under an isomorphism the preliminary
intervals, block shapes or canonical incidence tables coincide.
In the incidence case all ways of placing that same table differ
by its target stabilizer. In the two other cases the analogous
statement follows from the specified interval and block groups.
Thus in each case the two configurations presented for the last
table call differ only by the residual group. That call gives
equal answers and transports the full sets of minimizing maps by
precomposition with the inverse isomorphism. Take the least final
table over the trials and keep all tied maps. Their union is
nonempty and covariant since isomorphisms permute the trials.
In particular the union is stable under precomposition by every
input automorphism. All maps to this one table differ by such
automorphisms, so the union is the entire required coset.

\paragraph{The two query sizes.}
There are at most \(2m^5\) applications of
Proposition~\ref{prop:large-tables}. All queries have size at
most \(m/2\), and at most \(2m^8\le m^9\) have size above
\(m^{3/4}\). The local work and total number of queries are
\(m^{O(\log m)}\). With compressed palettes, the nondecreasing
worst-case cost \(f(m)\) for at most \(m\) points consequently
satisfies, for an absolute \(c\) and all sufficiently large \(m\),
\[
 f(m)\le m^9 f(\lfloor m/2\rfloor)
       +m^{c\log m} f(\lfloor m^{3/4}\rfloor).
\]
The second term absorbs local work and the bounded base cases.
Put \(L=\log m\). With \(C\ge3c+10\) the two inequalities
\[
 9L+C(L-1)^2\le CL^2-1,\qquad
 cL^2+\tfrac9{16}CL^2\le CL^2-1
\]
hold for all sufficiently large \(m\). Increasing the multiplicative
constant for the initial range, induction gives \(f(m)\le
C'2^{C\log^2 m}\). This proves the theorem.
\end{proof}

In the restricted row reduction, a configuration query comes from
a part of size at most \(\max\{d,4\}\), and the number of its points
is also bounded by the ambient action degree. The cost of answering
one query thus fits the \(n^{O(\log d)}\) bound. Substitution into
Theorem~\ref{thm:row} removes the oracle, giving in particular
Theorem~\ref{thm:string}. More explicitly, a query on \(q\) points costs \(2^{O((\log q)^2)}\), and \((\log q)^2\le\log n\cdot\log(\max\{4,d\})\). Multiplying by the bound on the number of queries only adds an absolute constant to the coefficient in the exponent. This also gives the unconditional matrix algorithm of Corollary~\ref{cor:matrix}.

\section{Records with local permutation groups}\label{sec:local}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Retain the counts of empty records separately. For other records of a given type, equality can be tested by comparing supports and checking membership of the resulting position permutation. Consolidate duplicates and include the positive multiplicity in the type, with its exact binary value. Thus neither a large multiplicity nor a change of representatives can affect the size of the subsequent construction except through the explicit input size. The type names, including any presented groups, are put in a fixed order.

Use a column for each remaining record and choose any representative \(x_c\) in each column. In the notation of Section~\ref{sec:row}, build the binary array
\[
 M(u,c,j)=\mathbf 1_{\{x_c(j)=u\}},\qquad G=H\times J_0 .
\]
A position \(j\) goes to \(j^{\theta_c}\) in the destination column \(c^\pi\). Under a simultaneous row permutation \(g\), the destination representative is therefore \(\theta_c^{-1}x_cg\). Injectivity gives the required sparsity, with zero as blank. A constant history suffices. Theorem~\ref{thm:row} and Theorem~\ref{thm:config} canonize this explicit array in \(N^{O(\log d)}\) time.

Column operations alone identify exactly the choices of order and representatives of the same records. In particular an element of \(H\) carries one record multiset to another if and only if some lift with that row permutation carries their arrays to one another. For the reverse construction match equal records and use their position permutations independently. Projecting the array transporter coset to \(H\) now gives all transporters of the records, including the full stabilizer on taking differences. Decode the chosen image, using the least representative in each coset on its ordered support and sorting the records. This is a fixed encoding of that image.
\end{proof}

For instance a record with group \(A_b\) distinguishes the two orientations of a support of size \(b\ge2\). With group \(S_b\) it only remembers the support. More generally a coset of labelings of a subset is represented by inverting its maps. In this application the local groups need not be conjugate, even for equal support sizes.

\begin{corollary}\label{cor:nested}
Let a group in \(\Gd\) act on a finite set of atoms. Terms formed by iterating colored sets, multisets, ordered tuples and records with local permutations on distinct children admit canonization and recovery of all atom transporters in \(N^{O(\log d)}\) time. The input may be a rooted acyclic description of size \(N\), with equal subterms interpreted as equal values independently of storage.
\end{corollary}
\begin{proof}
Discard zero counts and unreachable entries but keep the entire atom domain. Merge equal values from the bottom up by equality of the constructors and their contents, using the membership test above. Assign height zero to atoms and height one plus the maximum child height to a constructor, using zero as maximum for an empty list.

Maintain an ordered set of slots for the preceding layers, including all atoms, and the full target action preserving those layers. For each next height canonize the collection of distinct values there. A set is an unordered record of old slots. A multiset is a set of pairs of a slot and a positive count. A tuple is a set of pairs of a position and a slot, so repetitions pose no problem. Use the diagonal action on copies of the old slots indexed by the counts or positions that occur, with these indices fixed. Constructor names and colors are types. Local records use the slots themselves. Empty constructors supply fixed data. Include the old domain in the acting set, so the action remains faithful.

Apply Theorem~\ref{thm:local}, carry the pending data along a chosen transporter and sort the resulting distinct values into new slots. Each element of the stabilizer acts uniquely on these slots by evaluation, and every automorphism of the enlarged collection restricts to such an element. This preserves the full ambiguity on atoms and the group still embeds into the original atom group up to the chosen numberings. Finally canonize the indicator of the root slot, even for an atom. The reachable layers are invariantly determined by the root value. Hence this last stabilizer on atoms is exactly its stabilizer. The number of layers and the size of every domain used are polynomial in \(N\), without expansion of a shared subterm.
\end{proof}

\section{Canonizing graphs through invariant cores}\label{sec:cores}

We prove Theorem~\ref{thm:graph}. The graph decomposition is the one of
Ye, Chu and Zhang~\cite[Sections 4 and 5]{YCZ}. We use their rule for
choosing the core and their observation that only the last expansion of
the core requires trials. The two structural inputs to that rule are due
to Grohe, Neuen and Wiebking~\cite{GNW} and to Neuen~\cite{NeuenTopo}.
We give the details needed to turn the decomposition into a canonization
algorithm.

The distinction between a candidate numbering and a labeling of a
canonical graph will be important. Color refinement gives candidate
numberings of the core. These can include maps that fail to preserve
adjacency, and even an automorphism of the induced core may fail to
extend to the graph. We first impose the actual core data. We then
encode each component outside the core by its canonical marked graph
and a single injection into the core, taken up to a group on the
positions of the injection. Theorem~\ref{thm:local} canonizes all these
injections under one action on the core. This enforces compatibility
even when several components meet overlapping sets of core vertices.

\subsection{Covariant families of numberings}

Write $[r]=\{1,\ldots,r\}$, with $[0]=\varnothing$. A numbering of a
finite set $A$ is a bijection $\alpha$ from $A$ to $[|A|]$. We compose
maps from left to right. A family of numberings will be a nonempty coset
$\mathcal L=\alpha H$, with $H\le\Sym([|A|])$ acting on the target.
We refer to the elements of $[|A|]$ as slots. If $f$ is an isomorphism
of inputs carrying $A$ onto $A'$, covariance means that
\begin{equation}\label{eq:core-covariance}
             \mathcal L'=(f|_A)^{-1}\mathcal L .
\end{equation}
For a trial that distinguishes a vertex, we require this identity
between the trial at that vertex and the trial at its image. In
particular, the target groups of corresponding families agree as
subgroups on the same slots. Whenever a routine uses generators of a
target group, we give it the canonical presentation on those slots.

Here is a useful operation on a family. Express a datum $B$ on $A$
using one $\alpha\in\mathcal L$, canonize $B^\alpha$ under $H$, and
write $gH'$ for all maps in $H$ to the chosen image. Replace $\mathcal L$
by $\alpha gH'$. This family is independent of the initial choice of
$\alpha$ because replacing $\alpha$ by $\alpha h$ replaces $gH'$ by
$h^{-1}gH'$. If $f$ transports the datum and the original families
satisfy~\eqref{eq:core-covariance}, the new families do too. The same
argument applies to data on a derived domain by taking the full
preimage of the answer in $H$. In particular we can first canonize the
indicator of a distinguished subset, then restrict to the selected
target slots and number them in increasing order. The resulting group
is an image of a subgroup of $H$. Restriction without aligning the
subset would in general fail to give a fixed set of target slots.

\subsection{Refinement and small classes}

Throughout this section graphs are finite, undirected and simple.
When colors are present, a vertex carries a color and the two
orientations of an edge may carry different colors. Colors take values
in fixed ordered alphabets and are preserved by isomorphisms. Given a
partition $\mathcal P$ of the vertices of $P$, the next refinement
retains the old class of $v$ and records, for $B\in\mathcal P$ and
oriented colors $a,b$, the numbers
\begin{equation}\label{eq:core-counts}
 m_v(B,a,b)=
 \bigl|\{w\in B\cap N_P(v):
           \eta(v,w)=a,\ \eta(w,v)=b\}\bigr|,
\end{equation}
where $\eta$ is the oriented edge coloring. Vertices are in the same
new class precisely when these data, including the old class, agree.
The uncolored case has one oriented color. In particular, the
definition works on a complete graph whose oriented colors encode
both presence and absence of edges of another graph.

Fix an integer $t\ge2$. Start with the vertex color classes, giving
each seed in a set $A$ its own singleton class disjoint from all other
classes. Refine to stability by~\eqref{eq:core-counts}. Then split
every class of size between $2$ and $t$ into singletons. Continue
alternating these operations until neither changes the partition.
The \emph{closure} is the set of vertices in final singleton classes.
Write $\operatorname{cl}_t(P,A)$ for this operation on the underlying
uncolored graph. We will specify separately when using additional
colors.

The final partition is the coarsest refinement of the initial one
stable under both operations. Indeed, suppose a jointly stable
partition refines the current one. Counts into a current class are
sums of counts into its finer classes, so the stable partition still
refines the next color refinement. Every class of the stable partition
inside a current class of size at most $t$ must be a singleton. Thus
it also refines the result of each small split. This proves the claim
by induction. In particular, closure is equivariant, increases under
inclusion of seed sets, and is idempotent. For idempotence, the final
partition already refines the initial one obtained by making its entire
singleton set the seeds. The coarsest refinement property and
monotonicity give equality. There are at most $|V(P)|-1$ strict
refinements for a nonempty graph.

\begin{lemma}[Numbering the closure]\label{lem:core-refine}
Suppose the seed set has a covariant family of numberings with target
group in $\widehat\Gamma_t$. In time $(n+2)^{O(\log t)}$ on an
$n$-vertex graph with colors compressed to ordered ranks, one can
construct a covariant family of numberings of the closure with target
group in $\widehat\Gamma_t$. The numbering of the seeds induced by
each output map, using the inherited seed slots, belongs to the
original family.
\end{lemma}

\begin{proof}
Carry a family of numberings of the \emph{classes} of the current
partition. Its target group will preserve class sizes. Initially
canonize the vertex colors on the seed slots by
Theorem~\ref{thm:string}. Give each nonempty remaining color class a
fixed additional slot in increasing color order. This preserves the
seed restriction and is covariant.

Consider one refinement. For each new class $C$ form a column
containing the following entries.
\begin{enumerate}
\item An indicator vector on old slots specifies the parent class
of $C$.
\item The values $m_v(B,a,b)$ for $v\in C$ are indexed by the old
slot of $B$ and the ordered pair $(a,b)$.
\item One further entry gives $|C|$.
\end{enumerate}
The first two parts distinguish the columns. The last part ensures
that the sizes are visible in the image. The old target group acts
diagonally on the copies of the old slots, fixing the color indices
and the last row. Choose one old numbering and any ordering of the
columns. Canonize the matrix under this row action and the entire
symmetric group on the columns by Corollary~\ref{cor:matrix}. Different
old numberings and different column orders give inputs in the same
orbit. We use the column numbering from a transporter to the canonical
matrix, together with the column projection of its full stabilizer.

To check covariance, let $f$ identify two inputs at this step. Choose
corresponding old numberings and column orders using $f$. The two
matrices are then identical. The full transporter gives corresponding
families on the columns. Since changing either choice merely translates
the transporter, the projected numbering families satisfy
\eqref{eq:core-covariance} for all choices. To check the group bound,
a stabilizer element with trivial row action fixes every column by
distinctness. Thus the matrix stabilizer embeds in the row group, and
its projection on columns belongs to $\widehat\Gamma_t$. The parent
indicator ensures that the action on previously distinguished
singleton classes is inherited from an allowed old action.

For a small split, replace each affected slot by a consecutive interval
of length equal to the class size. Give each unaffected slot an
interval of length one. Place these intervals in the old slot order.
A new numbering over an old one may use every bijection within a split
class. Lift each generator of the old target group by matching the
corresponding intervals in order, and adjoin the symmetric group on
each split interval independently. These give the full group of lifts.
Its kernel on the old slots is the product of the new symmetric groups,
each of degree at most $t$. Closure of $\widehat\Gamma_t$ under
extensions proves the group bound. The use of all bijections ensures
covariance even though no ordering within a split class was given.

At termination, the singleton slots are determined by the target size
data. Restrict to those slots and number them in increasing order.
At every step the images of earlier seed classes form a specified set
of slots by the parent indicators and the interval construction.
Following these identifications gives the stated seed property.
The number of steps and the sizes of all matrices are polynomial in
$n+2$. Compress generators after each projection or lift. This proves
the time bound.
\end{proof}

As a first consequence, suppose some ordered tuple of $r$ distinct
vertices gives full closure when used as seeds. Try every such tuple,
with its prescribed order, testing for full closure first. For a
successful tuple, canonize the actual vertex colors and colored
adjacency on the resulting slots under the target group. This is a
string problem on the vertices and ordered pairs, with a separate
symbol for a nonedge. Take the least labeled graph over successful
trials and retain all maps giving it. The result is invariant because
isomorphisms biject the trials and transport their families. Every
automorphism takes a minimizing labeling to another such labeling, so
the answer is the full labeling coset. The cost is
$(n+2)^{O(r+\log t)}$. In a connected graph of maximum degree $d$,
one seed suffices for $t=\max(2,d)$. Each neighbor of a singleton
must, after stable refinement, lie in a class contained in its
neighborhood, of size at most $d$. Repeated splits propagate along
paths. This recovers the degree bound for connected graphs.

\subsection{Structural inputs and choice of the core}

For a graph $P$ and a vertex set $Z$, write $N_P(Z)$ for the vertices
outside $Z$ having a neighbor in $Z$. We choose the cuts using only the
underlying uncolored graph. Two different closure operations enter the
construction. Ordinary closure controls the size of $N_P(Z)$.
The other closure lets us number a large set starting from a single
distinguished vertex.

For the second operation, let $W$ be a nonempty connected graph. Use
three-dimensional Weisfeiler--Leman refinement on $W$. Initially
color an ordered triple by its equality and adjacency pattern. At a
round with coloring $\xi$, retain the color of $(x,y,z)$ and append
the multiset of triples
\[
  \bigl(\xi(u,y,z),\,\xi(x,u,z),\,\xi(x,y,u)\bigr),
                    \qquad u\in V(W).
\]
The same $u$ occurs in all three entries. Order the signatures by
sorting each multiset and comparing the resulting data
lexicographically. Assign consecutive color names in this order.
At the first stable partition write $\xi_\infty$ for the coloring and
put $\chi_W(v,w)=\xi_\infty(v,w,w)$. A diagonal class is a fiber of
$v\mapsto\chi_W(v,v)$. Define
$\operatorname{cl}_t(W,\chi_W,A)$ by using the complete graph with
vertex colors $\chi_W(v,v)$ and, on distinct ordered pairs, arc colors
\[
             \bigl(\mathbf 1_{\{v,w\}\in E(W)},\chi_W(v,w)\bigr).
\]
Thus nonneighbors also contribute to~\eqref{eq:core-counts} in this
operation.

\begin{proposition}[Structural inputs]\label{prop:core-structure}
Suppose $P$ has no subdivision of $K_h$, where $h\ge3$.
\begin{enumerate}
\item If $t\ge3h^3$ and $D=\operatorname{cl}_t(P,A)$ for any $A$,
then $|N_P(Z)|<h$ for every component $Z$ of $P-D$.
\item There is an absolute constant $c$ such that, for $t\ge ch^5$
and every nonempty connected induced subgraph $W$ of $P$, some
diagonal class $X$ satisfies
\begin{equation}\label{eq:core-anchor}
      X\subseteq\operatorname{cl}_t(W,\chi_W,\{v\})
                       \quad\text{for every }v\in X.
\end{equation}
The first such class in diagonal color order can be found in
polynomial time.
\end{enumerate}
\end{proposition}

The first assertion is \cite[Theorem 4.1]{GNW} in the form of
\cite[Theorem 3.3]{NeuenTopo}. For the second, apply
\cite[equation (1), Theorem 4.1 and Corollary 4.2]{NeuenTopo} to
$W$, which inherits the exclusion. We spell out why the stopping rule
for refinement causes no change to these applications, following
\cite[Proposition 4.6]{YCZ}. Continuing to joint stability can only
increase the singleton set, so~\eqref{eq:core-anchor} persists. For
the first assertion, use the final singleton set $D$ itself as the
seed set in the cited theorem. By idempotence even joint stability
from $D$ gives no additional singletons, so any earlier termination
has exactly the same singleton set. The color order of diagonal
classes is invariant. The triple coloring stabilizes in polynomially
many rounds, and testing~\eqref{eq:core-anchor} for all the classes
uses at most $|V(W)|$ computations of closure.

\begin{definition}[Pieces and expansion]\label{def:core-rule}
A piece $(P,S)$ is a nonempty connected induced graph with its original
colors and a marked subset $S$ called its old boundary. Isomorphisms
must carry the marked subset onto the marked subset. The interior is
$V(P)\setminus S$. Fix $b\ge2$ and $t=b^5$. Start with the connected
components as pieces with empty old boundary. In each piece proceed
as follows.
\begin{enumerate}
\item Initialize $D=\operatorname{cl}_t(P,S)$.
\item While $|D|\le b$ and $P-D$ has exactly one component, put
$W=P-D$. Take the first diagonal class $X$ satisfying
\eqref{eq:core-anchor}. If none exists, declare failure. Otherwise
replace $D$ by $\operatorname{cl}_t(P,D\cup X)$. Record the set before
each expansion and the class that was added.
\item Require $D\ne\varnothing$. For each component $Z$ of $P-D$ put
$U_Z=N_P(Z)\subseteq D$. Require
\begin{equation}\label{eq:core-size}
           |U_Z|\le b,\qquad |Z\cup U_Z|<|V(P)|.
\end{equation}
If any check fails, declare failure. Otherwise $D$ is the core and
we continue recursively on the children
\[
                 (P[Z\cup U_Z],\, U_Z).
\]
The child carries the original colors and its new mark $U_Z$.
The old mark $S$ is retained on the parent core.
\end{enumerate}
\end{definition}

\begin{lemma}[Uniform parameters]\label{lem:core-search}
Try $b=2,4,8,\ldots$ with $t=b^5$ until the construction succeeds on
the entire input. The search takes polynomial time and its result is
invariant. For every $h\ge3$ such that the graph excludes a subdivision
of $K_h$, the selected parameters satisfy $b=O(h)$ and $t=O(h^5)$.
At most $n^2$ pieces occur in any attempt on an $n$-vertex graph.
\end{lemma}

\begin{proof}
This is the single input version of the construction in
\cite[Definition 4.7, Lemmas 4.8, 5.8 and 9.1]{YCZ}.
Isomorphisms preserve ordinary closure, the ordered list of candidate
classes in each connected remainder and the test in
\eqref{eq:core-anchor}. Hence the entire sequence of expansions,
including the children or the event of failure, is invariant. Each
expansion adds a nonempty set disjoint from the old core, so there
are at most $n$ expansions in a piece.

Take $b\ge h-1$ and $b^5\ge\max\{3h^3,ch^5\}$. Proposition
\ref{prop:core-structure} supplies an eligible class whenever needed.
If the initial $D$ is empty, the piece is connected and nonempty, so
an expansion takes place. The final $D$ is always an ordinary closure.
The first part of the proposition gives $|U_Z|\le h-1$. If at least
two components remain, each child omits the vertices of all the other
components. If exactly one remains, the loop ended with $|D|>b$, so
the child omits a vertex of $D$. This proves the strict decrease in
\eqref{eq:core-size}. Every child is connected since each vertex of
$U_Z$ has a neighbor in $Z$. It inherits the exclusion, so induction
proves success. The first power of two satisfying these sufficient
conditions is $O(h)$.

A child has interior $Z$, contained in the interior of the parent
since $S\subseteq D$. Siblings have disjoint interiors. Thus at any
depth there are at most $n$ pieces, and strict decrease gives at most
$n$ depths. These bounds apply to failed attempts as well, since the
tests precede recursion. Once $t\ge n$, the initial closure is full
at every root. Consequently only $O(\log(n+2))$ polynomial-time
attempts are necessary. The algorithm need not know $h$ or $c$.
\end{proof}

\subsection{Numbering a core from the last expansion}

\begin{lemma}\label{lem:core-trials}
For a successful piece $(P,S)$ we can produce a nonempty list of
at most $|V(P)|+1$ trials. Each trial gives a candidate family of
numberings of $D$ with target group in $\widehat\Gamma_t$. Every
marked isomorphism bijects the trials and transports corresponding
families as in~\eqref{eq:core-covariance}. The work is
$(n+2)^{O(\log t)}$ per piece.
\end{lemma}

\begin{proof}
We adapt the last expansion argument of
\cite[Proposition 4.9]{YCZ}. If there was no expansion, the single
trial uses all bijections of $S$ onto $[|S|]$ as seed family. Since
$|S|\le b\le t$, its target group is allowed. Apply
Lemma~\ref{lem:core-refine} to the ordinary closure.

Otherwise let $D_0$ be the set just before the last expansion, let
$W=P-D_0$ and let $X$ be the class added in that expansion. Then
\[
      |D_0|\le b,\qquad D=\operatorname{cl}_t(P,D_0\cup X).
\]
For every $v\in X$ make a trial. Use Lemma~\ref{lem:core-refine}
on the pair coloring of $W$ with just $v$ as seed. By
\eqref{eq:core-anchor} its closure contains $X$. Canonize the indicator
of $X$ on the closure slots by Theorem~\ref{thm:string}, then restrict
the resulting family to $X$ and renumber in induced order. This
gives a covariant family for corresponding pointed inputs. Take its
product with all numberings of $D_0$ into a separate interval. The
sets $D_0$ and $X$ are disjoint, and the product group belongs to
$\widehat\Gamma_t$. A final application of Lemma~\ref{lem:core-refine}
to ordinary closure now gives the required family on $D$.

All earlier expansions enter this computation only through the
invariant set $D_0$. Its size permits us to start afresh with the
symmetric group there. In particular, there is no product of numbers
of trials over successive expansions. The asserted bound follows
from the two refinement calls and one string call per trial.
\end{proof}

\subsection{Boundary records and extension of core maps}

Process the pieces from smaller to larger, with $b,t$ fixed throughout
the successful decomposition. At a piece we will return an actual
labeled marked graph, one labeling to it and generators of its full
marked automorphism group. A canonical graph here retains the original
vertex and arc colors and the boundary indicator. We use a fixed
serialization of such graphs, including their orders, to compare
them. All occurrences of the same marked isomorphism type therefore
have the same canonical graph once the induction has been proved.

For a child indexed by $Z$, let $\lambda_Z$ be its labeling to its
canonical graph $T_Z$. For a fixed occurring type $T$, write $B_T$
for the marked set in $T$, set $s_T=|B_T|$, and let
$\beta_T\colon[s_T]\to B_T$ list the marked vertices in increasing
order. Put
\[
 \Theta_T=\{\theta\in S_{s_T}:
       \beta_T a=\theta\beta_T\text{ for some }a\in\Aut(T)\}.
\]
Here $\Aut(T)$ preserves the mark setwise. Compute $\Theta_T$ by
restricting generators, retaining access to lifts. If $T_Z=T$, set
\begin{equation}\label{eq:core-row}
              y_Z=\beta_T\lambda_Z^{-1}\colon [s_T]\longrightarrow D.
\end{equation}
Its image is $U_Z$. The record of the child on $D$ is
$(T,\Theta_T y_Z)$. Indeed, replacing $\lambda_Z$ by $\lambda_Z a$
precomposes $y_Z$ by the inverse of the induced permutation on
$[s_T]$. All such permutations occur. Thus the record is independent
of the child labeling, even when very few permutations of $U_Z$ extend
to automorphisms of the child. Write $\mathcal R$ for the multiset of
these records, including each child once.

\begin{lemma}[Extension criterion]\label{lem:core-extension}
Suppose child labeling cosets have been obtained for two marked
pieces with their respective cores. Let $f\colon D\to D'$ be an
isomorphism of their colored induced cores carrying $S$ onto $S'$.
Then $f$ extends to a marked isomorphism of the pieces if and only if
$\mathcal R^f=\mathcal R'$. Any matching of equal records after the
action of $f$ can be used to construct an extension.
\end{lemma}

\begin{proof}
An extension sends components of $P-D$ to components of $P'-D'$.
It carries their boundaries with them. On matched children $Z,Z'$
of type $T$ its restriction, expressed using $\lambda_Z$ and
$\lambda_{Z'}$, is an automorphism of $T$. Its restriction to the
boundary gives
\begin{equation}\label{eq:core-transport}
                   y_Z f=\theta y_{Z'}
                        \qquad(\theta\in\Theta_T).
\end{equation}
This proves necessity, including multiplicities.

Conversely choose a matching and for each matched pair use
\eqref{eq:core-transport}. The two injections determine $\theta$
uniquely. Lift it to $a\in\Aut(T)$ with $\beta_T a=\theta\beta_T$.
The map $\lambda_Z a\lambda_{Z'}^{-1}$ agrees with $f$ on $U_Z$
by~\eqref{eq:core-row} and maps the interior bijectively onto $Z'$.
All these maps agree on overlaps because their boundary values come
from the same $f$. They combine with $f$ to give a bijection.
Every edge with an endpoint outside the core is in the child of
that endpoint. There are no edges between different interiors or
from an interior to core vertices outside its boundary. Thus the
bijection preserves edges, nonedges and the colors in both directions.
The old mark lies in $D$, so it too is preserved.
\end{proof}

\begin{example}[The support can lose information]\label{ex:cyclic}
Consider a cut with boundary \(\{a,b,c\}\) and a component consisting of a triangle. Give its edges oriented colors that distinguish the two directions of a cyclic order. Match its vertices to the boundary by three otherwise identical edges, and take the boundary independent. The marked child induces \(C_3\) on its boundary. Any transposition preserves the support, but it reverses the cyclic order and cannot extend. This example concerns the extension test at a cut, independently of how the cut is chosen.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
 slot/.style={circle,draw=ink,fill=ink!5,minimum size=6.5mm,inner sep=0pt},
 vtx/.style={circle,draw=sea,fill=sea!10,minimum size=6mm,inner sep=0pt},
 arc/.style={draw=sea,thick,-{Stealth[length=2mm]}}]
\foreach \x/\lab in {0/a,1.35/b,2.7/c} {
 \node[slot] (l\lab) at (\x,0) {\(\lab\)};
 \node[slot] (r\lab) at (\x+7,0) {\(\lab\)};
}
\foreach \p/\x in {l/0,r/7} {
 \node[vtx] (\p1) at (\x,-1.1) {\(1\)};
 \node[vtx] (\p2) at (\x+1.35,-1.95) {\(2\)};
 \node[vtx] (\p3) at (\x+2.7,-1.1) {\(3\)};
 \draw[arc] (\p1)--(\p2);
 \draw[arc] (\p2)--(\p3);
 \draw[arc] (\p3) to[bend left=8] (\p1);
}
\draw[ink] (la)--(l1) (lc)--(l3);
\draw[ink,preaction={draw=white,line width=3pt}] (lb)--(l2);
\draw[ink,preaction={draw=white,line width=3pt}] (ra)--(r1) (rb)--(r3);
\draw[ink,preaction={draw=white,line width=3pt}] (rc)--(r2);
\node[ink] at (1.35,-2.75) {\(C_3(a,b,c)\)};
\node[ink] at (8.35,-2.75) {\(C_3(a,c,b)\)};
\node[align=center] at (4.85,-1.25) {Same support\\distinct records};
\end{tikzpicture}
\caption{Arrows show the distinguished direction. The boundary is fixed pointwise when comparing the two attachments.}
\end{figure}

\subsection{Canonizing a trial and recovering its group}

Fix a trial of Lemma~\ref{lem:core-trials}. Under its candidate family
canonize the induced graph on $D$, including original colors and the
indicator of $S$. Use the string action on vertices and ordered pairs
described after Lemma~\ref{lem:core-refine}. Keep the full family
$\alpha H$ giving this image. The group $H$ belongs to
$\widehat\Gamma_t$. On the numbered core form the records
\[
             \bigl(T_Z,\Theta_{T_Z} y_Z\alpha\bigr)
                         \qquad (Z\text{ a component of }P-D).
\]
Use Theorem~\ref{thm:local} with point group $H$ and parameter $t$.
It allows the groups $\Theta_T$ to be unrestricted. Write
$\gamma L$ for the resulting family of numberings of $D$, so
$\gamma\in\alpha H$ and $L\le H$ is the stabilizer of the chosen
record multiset on the target slots. With no children this step leaves
$\alpha H$ unchanged. Both the core image and the multiset image are
independent of representatives by~\eqref{eq:core-covariance} and the
definition of a record.

\paragraph{A labeled piece.}
Place the core first in its selected slots. For every record take the
lexicographically least representative $x$ of its injection orbit.
Successive point stabilizers compute this representative in polynomial
time by choosing at each position the least attainable value while
fixing the earlier choices. Order the records by $(T,x)$. For each
in turn take a copy of $T$, identify its marked vertex $\beta_T(i)$
with core vertex $x(i)$, and give its unmarked vertices the next
consecutive slots in their order in $T$. The mark of this copy is used
only for identification. The output mark is the image of $S$ on the
core. Keep the original colors everywhere, and record an edge on
the core only once. The identifications agree there since they arise
from actual child labelings. Copies with identical records give the
same labeled graph in any order.

To see explicitly that the output is attained, match each actual
child with the copy for its record in the numbering $\gamma$.
If $x=\theta y_Z\gamma$, lift $\theta$ to $a\in\Aut(T)$ as above
and replace $\lambda_Z$ by $\lambda_Z a^{-1}$. The injection computed
from this new labeling is $x$ in core coordinates. Thus the assembled
graph comes with a labeling $\ell$ from the original piece restricting
to $\gamma$ on $D$.

\paragraph{All maps within the trial.}
Work on the original piece and put $L_D=\gamma L\gamma^{-1}$.
Every element of $L_D$ preserves the marked core and $\mathcal R$.
The group
\[
  F=\{a\in\Aut(P,S):D^a=D,\ a|_D\in L_D\}
\]
maps onto $L_D$ by Lemma~\ref{lem:core-extension}. The family
$F\ell$ consists of all labelings onto the assembled graph whose core
restriction lies in $\gamma L$. Indeed every member has such a
restriction. Conversely a labeling $\ell'$ to this graph with such a
restriction satisfies $\ell'\ell^{-1}\in F$. Here and below
$\Aut(P,S)$ means the color-preserving automorphisms stabilizing $S$
setwise.

We construct generators of $F$ without listing the family of
labelings.
\begin{enumerate}
\item For each generator of $L_D$ match equal records after applying
that generator. Lift the matched maps by
Lemma~\ref{lem:core-extension}. This gives one extension for each
generator of the image.
\item For each child take generators of the pointwise stabilizer of
its boundary in its marked automorphism group. Extend by the identity
elsewhere. These maps preserve the entire piece because the interior
has no other neighbors.
\item Within each class of identical records on $D$, fix one child.
For every other child in the class choose an isomorphism from the
fixed child to that child equal to the identity on their common
boundary. Such an isomorphism is furnished by
\eqref{eq:core-transport} with $f$ the identity. Exchange the two
interiors using this map and its inverse and fix all remaining
vertices.
\end{enumerate}
For completeness, composing an element of $F$ with a suitable product
of inverses of the first lifts leaves an element fixing $D$
pointwise. Such an element can permute interiors only within classes
of equal records. The exchanges in the third step generate the
entire symmetric group in each class. After cancelling the induced
permutations, what remains acts independently within each child and
fixes every boundary point. These are precisely the actions supplied
by the second step. Thus the displayed group and the family $F\ell$
are computed exactly.

\paragraph{Combining trials.}
Minimize the entire labeled marked graph over the trials. This
comparison uses only the output graph and its colors and mark.
A marked isomorphism takes trials to corresponding trials. It carries
the initial core families onto the corresponding families, and the
record multiset is transported because child labelings are complete
by induction. Hence the successive canonizations give identical
images in corresponding trials. The assembly from those images is
deterministic, and the description of $F\ell$ by its core restriction
shows that the trial families are transported as well.

It follows that the minimum is canonical. To prove completeness of
the maps to it, choose a winning labeling $\ell_0$. For any
$a\in\Aut(P,S)$, covariance applied to $a^{-1}$ puts $a\ell_0$ in a
winning family. Conversely any labeling to the same minimum differs
from $\ell_0$ by an element of $\Aut(P,S)$. Thus the union of the
winning families is exactly $\Aut(P,S)\ell_0$. For every winning
family $F_i\ell_i$ take generators of $F_i$ and add
$\ell_i\ell_0^{-1}$. These permutations generate $\Aut(P,S)$ by
the union identity. Conjugating to the labeled graph gives the group
needed at the next level. No restriction on its composition factors
is necessary. Only the candidate action used within an individual
trial had to satisfy the group bound.

\subsection{Proof of the graph theorem}

\begin{proof}[Proof of Theorem~\ref{thm:graph}]
Use Lemma~\ref{lem:core-search} and process the resulting pieces in
increasing order of size. The trial argument proves the induction
claim for each piece, starting with the case of an empty attachment
multiset. Sort the connected components by their complete canonical
graphs and give them consecutive intervals. In addition to the
internal generators use exchanges of equal components via their
canonical labelings. As in the kernel argument above, these yield
the full automorphism group. The empty graph has the empty labeling
and the trivial group.

Order the original color names once, work with their ranks and retain
the inverse dictionary for the final output. In particular children
are compared using the same color names throughout. The sizes of the
resulting graphs, tables and permutation domains are polynomial in
$n+2$. At a piece there are at most $n+1$ trials. Each has a polynomial
number of applications of Lemma~\ref{lem:core-refine},
Theorem~\ref{thm:string} and Theorem~\ref{thm:local}, with parameter
$t$ and inputs of polynomial size. A type can be stored as the
actual labeled child graph with its mark. Its group is stored by
compressed generators. Neither the comparison nor the extension of
a boundary map calls the child algorithm again. Computing restrictions,
pointwise kernels and lifts and compressing generating sets are
polynomial permutation group operations. Thus each piece costs
$(n+2)^{O(\log t)}$, including recovery of the output group.

There are at most $n^2$ pieces and the search for parameters costs
polynomial time. Since $t=b^5$ and $b=O(h)$, the total time is
$(n+2)^{O(\log h)}$, with polynomial overhead for reading and
restoring the original color names. This proves the theorem.
\end{proof}

In fact, success of the construction at any $b$ certifies an
$(n+2)^{O(\log b)}$ bound on that input, even if no excluded
subdivision is specified. The structural results were used only to
guarantee success by a given parameter value. All properties needed
for canonization at a successful value were checked in the construction.

\section{Consequences}\label{sec:consequences}

\begin{corollary}\label{cor:relational}
An explicitly listed finite relational structure whose Gaifman graph excludes a subdivision of \(K_h\) can be canonized in \(N^{O(\log h)}\) time, with its full labeling coset. The bound is uniform in the arities.
\end{corollary}

\begin{proof}
Two distinct elements are adjacent in the Gaifman graph when they occur together in a tuple. Construct this graph explicitly, and use its decomposition from Section~\ref{sec:cores}. Carry the induced graph as additional data throughout. In particular a child retains all inherited edges between its boundary vertices even when a tuple giving rise to one of these edges is absent from the child.

At a piece retain the tuples with support contained in it. After imposing the colored graph and mark on the core, impose also all tuples supported there. Represent \((a_1,\ldots,a_q)\) by the injection \(i\mapsto(i,a_i)\) into the product of position indices with core slots, with trivial local group and type naming the relation and arity. The diagonal action fixes indices. Include the core slots in the action and take full preimages. Theorem~\ref{thm:local} applies even for repeated entries. Nullary data are kept verbatim.

Every support is a clique in the inherited graph. If it meets an interior component outside the core it lies entirely in that component and its boundary. Thus every tuple is covered, and a tuple counted in two pieces is entirely on their common vertices. Taking unions of the transported relations reconstructs the original data. Equivalently, a prescribed multiplicity can be carried as a color and retained once on overlaps. The extension criterion and generator construction therefore hold verbatim for marked structures with the inherited graph included in their types. At the root that graph is determined by the relations, so forgetting it loses no automorphisms. The domains and all explicitly retained lists per piece have size polynomial in \(N\).
\end{proof}

\begin{corollary}
On graphs of treewidth \(w\), of Euler genus \(g\), or of maximum degree \(\Delta\), the same graph algorithm takes respectively
\[
 n^{O(\log(w+2))},\qquad n^{O(\log(g+2))},\qquad
 n^{O(\log(\Delta+2))}.
\]
If deletion of some \(a\) vertices leaves a graph excluding a subdivision of \(K_h\), the bound is \(n^{O(\log(h+a))}\). No deletion set is required.
\end{corollary}
\begin{proof}
Treewidth does not increase under contraction, since the two intersecting subtrees of bags of an edge may be united. A clique of order \(r\) requires a bag of size at least \(r\) by the Helly property for subtrees. Thus one can take \(h=\max(3,w+2)\). For the genus assertion, suppress the internal vertices of the subdivision in an embedding. Euler's edge bound for a simple embedded complete graph of order \(r\ge3\) gives \(r(r-1)/2\le3r-6+3g\), hence \((r-3)(r-4)\le6g\). Take \(h=5+\lceil\sqrt{6g}\rceil\). For maximum degree, each branch vertex needs \(h-1\) incident edges, giving \(h=\max(3,\Delta+2)\).

Finally, in a subdivision of \(K_{h+a}\) discard a deleted branch vertex whenever one occurs. For each deleted internal vertex discard one endpoint of its branch path. At most \(a\) branch vertices have been discarded. Every path between two retained branch vertices is untouched, leaving a subdivision of \(K_h\), a contradiction.
\end{proof}

\paragraph{Parameter dependence.}
The decomposition uses only a polynomial number of pieces, and the last expansion uses only a linear number of trials at each piece. The exponent depending on \(h\) enters through the restricted permutation actions on the core. Even when many children have interchangeable attachments, the algorithm charges their unrestricted local permutations only through the size of the array. A fixed-parameter bound for the graph problem would require further control of the actions that remain on the rows.

\appendix
\section{The chain estimate}\label{app:chains}

We give the proof of the orbit-sensitive bound of \cite[Theorem 6.2]{A}, including the two ways it passes to smaller actions. This explains why the chain in Section~\ref{sec:pins} uses the kernel on the whole current orbit.

\begin{lemma}\label{lem:chainbound}
For a group \(G\) acting on at most \(n\) points, \(n\ge2\), and a point \(p\), one has \(\lambda(G,p)\le 2\log n-1\).
\end{lemma}

\begin{proof}
Write \(e(G)\) for the maximum length of a chain as in the definition of \(\lambda\) with both orbit conditions omitted. Every step contributes a factor \(60\) to the order. Thus
\[
 e(G)\le \tfrac15\log|G|,\qquad e(S_r)\le v_5(r!)\le r/4,
\]
where \(v_l\) denotes the exponent of the prime \(l\). Solvable groups have \(e=0\). For \(K\triangleleft G\) we have \(e(G)\le e(K)+e(G/K)\). In fact for each epimorphism \(\psi:Y\to A_5\) in the chain the normal subgroup \(Y\cap K\) either maps onto \(A_5\) or maps trivially. In the first case intersect both groups of the pair with \(K\), and in the second project to \(G/K\). Each resulting list remains nested.

For the affine group on \(q^a\) points, \(q\) prime, choose \(l\in\{3,5\}\) different from \(q\). Put \(b=\operatorname{ord}_l(q)\). The order formula gives
\[
 e(\operatorname{AGL}_a(q))\le\sum_{i=1}^{a}v_l(q^i-1)
 =\lfloor a/b\rfloor v_l(q^b-1)+v_l(\lfloor a/b\rfloor !)
 \le\tfrac32\log(q^a).
\]
Here raising a number congruent to one modulo the odd prime \(l\) to the \(l\)-th power raises its difference valuation by one, and raising it to an exponent prime to \(l\) leaves that valuation unchanged, by binomial expansion.

Consider a pair with upper group \(Y\), quotient map \(\psi\), kernel \(N\) and orbit \(O=p^Y\). The conditions for counting it are
\(\psi(Y_p)=A_5\) and \(\psi(Y_{(O)})=1\). We use the following fact repeatedly. If several normal subgroups of a common group map onto \(A_5\), their intersection does too. Indeed the commutator of two lies in their intersection and maps onto the perfect group \(A_5\). Iterate.

\paragraph{Passing to a normal subgroup.}
We claim \(\lambda(G,p)\le\lambda(K,p)+e(G/K)\). If \(\psi(Y_p\cap K)=1\), project the pair \(N_p\triangleleft Y_p\) to \(G/K\). This contributes to \(e(G/K)\). Otherwise the image is all of \(A_5\) by normality in \(Y_p\). Put \(L=Y\cap K\). The pointwise stabilizers in \(L\) of the \(L\)-orbits in \(O\) are normal in \(L\), conjugate under \(Y\), and together intersect in a subgroup of \(Y_{(O)}\). Their images must all be trivial by the commutator fact. Thus restricting \(\psi\) to \(L\) gives a pair counted at \(p\) in \(K\). As before each list is a chain.

\paragraph{Passing to blocks.}
If \(\beta\) is the block of \(p\) in an invariant partition, we claim
\[
 \lambda(G,p)\le\lambda(G,\beta)+\lambda(G_\beta,p).
\]
Let \(L\) fix individually the blocks meeting \(O\) in the action of \(Y\) on blocks. If \(\psi(L)=1\), the original pair counts at \(\beta\) since \(Y_p\le Y_\beta\). Otherwise \(L\) maps onto \(A_5\). Within \(L\) the kernels on the intersections of those blocks with \(O\) are conjugate under \(Y\), normal in \(L\), and intersect in \(Y_{(O)}\). Thus each has trivial image. Now \(L\) and \(Y_{(\beta\cap O)}\) are normal in \(Y_\beta\) with intersection of trivial image. Hence \(\psi(Y_{(\beta\cap O)})=1\). As \(p^{Y_\beta}=\beta\cap O\), the restricted pair counts at \(p\) in \(G_\beta\). This proves the claim. Passing to the induced faithful action on the relevant orbit or block preserves all counted pairs, since its kernel inside each upper group fixes that pair's orbit pointwise.

\paragraph{Induction on degree.}
For a nonempty longest chain restrict the first upper group to the orbit of \(p\), of size \(m\ge5\). The induced group \(P\) is transitive and has a transitive normal subgroup with quotient \(A_5\). All pairs survive. In the imprimitive case with \(r\) blocks of size \(q\), the block inequality and induction give \(2\log r-1+2\log q-1<2\log m-1\).

For primitive \(P\) use the O'Nan--Scott alternatives~\cite{LPS88,Cam99} and solvability of the outer automorphism group of a nonabelian finite simple group~\cite{DM96}.
\begin{enumerate}[label=(\roman*)]
\item The affine estimate gives \(\tfrac32\log m\le2\log m-1\).
\item In the almost simple case every nontrivial normal subgroup contains the simple socle, so a transitive one cannot give the quotient \(A_5\).
\item In the diagonal case \(m=|T|^{r-1}\), \(r\ge2\), with normal subgroup \(T^r\) for \(T\) nonabelian simple and quotient contained in \(\operatorname{Out}(T)\times S_r\). Hence \(e(P)\le(2/5)\log m+r/4\le(9/10)\log m\).
\item In the remaining product action \(P\le S_q\wr S_r\), \(m=q^r\), \(q,r\ge2\). Enlarge to the wreath product. The normal subgroup inequality charges at most \(r/4\) outside the base. Split off one coordinate at a time inside \(S_q^r\) by the block inequality. The bound is \(r(2\log q-1)+r/4\le2\log m-1\).
\end{enumerate}
This gives the asserted estimate for \(m\le n\).
\end{proof}

\section{A base from high homogeneity}\label{app:base}

We give a version of the separation argument of \cite[Theorem 8.1]{A}. We use Hoeffding's comparison for the fourth moment to keep track of an explicit constant. In this and the next appendix a set is \emph{definable over \(u\)} if it is a union of classes of the coloring \(a\mapsto\chi(u,a)\). More generally, by repeated extension counting, the color of a prefix determines the number of extensions of any specified color up to the arity bound. Hence it determines counts subject to any tests on the colors of selected coordinates of the extended tuple.

\begin{lemma}\label{lem:basecheck}
Suppose a coherent configuration on \(m\) points is \(h\)-homogeneous and fails \((h+1)\)-homogeneity, with \(h\ge6\). If its arity \(w\) is at least \(h+c_0\log m\), where \(c_0=2\,000\,000\), there is a tuple \(u\) of length less than \(h+c_0\log m\) such that the colors \(\chi(u,a)\) distinguish all points.
\end{lemma}

\begin{proof}
Fix \(h-6\) distinct entries as a prefix. On the remaining points use the colors with that prefix attached, reducing the arity accordingly. This preserves coherence because coincidences with the prefix are visible. Every color of injective \((h+1)\)-tuples occurs over every such prefix by extension counting. We are reduced to \(h=6\) and write \(m\) for the remaining size. Prefix entries themselves are distinguished by equality. If \(m<16\), list all the remaining points.

On the point set \(V\) choose a nonempty color class \(R\) of injective seven-tuples of density at most \(1/2\) among those tuples. Each ordered six-tuple of distinct points has the same number \(\rho\) of completions in any one missing coordinate, by homogeneity and then counting \(|R|\). Thus \(1\le\rho\le(m-6)/2\). For an ordered injection \(z\) of length five put
\[
 X_z(a,b)=\mathbf 1_{\{(z,a,b)\in R\}}.
\]
The resulting digraph is regular of in- and out-degree \(\rho\) off \(z\), with \(z\) isolated. For uniform \(z\) the joint law of arcs on up to six specified distinct points and their incidences with \(z\) is independent of the choice of those points. Indeed count the extensions by \(z\) over the tuple of specified points. Also, for a set \(D\) definable over \(u\), the color \(\chi(u,z,a)\) determines the number of arcs from \(a\) into \(D\).

Start \(u\) with four distinct points, and let \(D\) consist of those points. Write \(d=|D|\). While \(d\rho<m/4\), the mean number of arcs from outside \(D\) into it is
\[
 \frac{(m-d)d(m-5)\rho}{m(m-1)}\ge d\rho/2 .
\]
Choose \(z\) attaining at least this mean and adjoin to \(D\) all outside points with an arc into \(D\). Appending \(z\) to \(u\) makes the enlarged set definable. Its size is at least \(3d/2\) and at most \(d+d\rho<m/2\). After at most \(2\log m\) steps we therefore have \(4\le d\le m/2\) and \(d\rho\ge m/4\).

Fix distinct \(a,a'\) of the same color over \(u\). They lie together in \(D\) or outside it. Let \(Q\) be whichever of \(D,V\setminus D\) avoids them. Choose \(z\) uniformly subject to avoiding them as well. Put
\[
 M=m-2,\quad q=|Q|,\quad r=\min(q,M-q),\quad v=r\rho/M .
\]
We have \(r\ge d-2\ge d/2\), hence \(v\ge1/8\). On \(V'=V\setminus\{a,a'\}\) let
\[
 f(b)=X_z(a,b)-X_z(a',b),\quad Z=\sum_{b\in Q} f(b),
 \quad \zeta=\sum_{b\in V'}f(b),\quad \eta=\sum_{b\in V'}f(b)^2.
\]
If \(Z\ne0\) the colors over \((u,z)\) differ. We have \(|\zeta|\le1\) by regularity and \(\eta\le2\rho\). Moreover
\[
 \mathbb E\eta=\frac{2\rho(m-6-\rho)}{m-6}\ge\rho.
\]
Indeed the conditional mean is the same for every ordered pair by homogeneity. Average instead over \(z\) first and then over ordered pairs avoiding it. For each \(b\) outside \(z\) there are \(2\rho(m-6-\rho)\) pairs avoiding \(b\) with exactly one arc to \(b\).

For moments through order four we may replace \(Q\) by an independent uniform \(q\)-subset of \(V'\). Expand each power. A monomial involves at most four points besides \(a,a'\), so its expectation over \(z\) depends only on the equality pattern, even with the avoidance condition. This proves the replacement for the averaged moments. In the replaced experiment the conditional second moment given \(z\) is
\[
 \frac{q(M-q)\eta+q(q-1)\zeta^2}{M(M-1)}
 \ge \frac{r}{2M}\eta .
\]
Consequently \(\mathbb E Z^2\ge v/2\).

For the fourth moment take the smaller sample, either the random set or its complement in \(V'\), of size \(r\). Center its summands by subtracting \(\zeta/M\). For fixed \(z\), Hoeffding's convex comparison~\cite[Theorem 4]{Hoe63} bounds the fourth moment of this centered sum by that for \(r\) independent uniform draws with replacement. Each centered draw has absolute value at most two, variance at most \(2\rho/M\) and fourth moment at most \(8\rho/M\). Expanding the independent sum gives at most \(8v+12v^2\). Up to sign the centered sum differs from the desired sum by a constant of absolute value at most one, including in the complement case. Thus
\[
 \mathbb E Z^4\le8(1+8v+12v^2)\le1120v^2,\qquad
 \Pr(Z\ne0)\ge\frac{(\mathbb E Z^2)^2}{\mathbb E Z^4}\ge\frac1{4480}.
\]
The last step is Cauchy--Schwarz. Any tuple meeting the pair separates it by equality, so the same separation bound holds without the avoidance condition.

Append \(\lceil12000\ln m\rceil\) independent five-tuples to \(u\). For any pair the probability of remaining indistinguishable is at most \(m^{-12000/4480}\), since colors project to every subtuple. The union bound over pairs is less than one. All tuples used, even allowing eleven more coordinates for extension counts, fit within the stated arity, since the length after the initial prefix is at most \(4+10\log m+5\lceil12000\ln m\rceil\). This proves existence. The algorithm in Section~\ref{sec:deduction} enumerates bases deterministically.
\end{proof}

\section{Matching highly homogeneous parts}\label{app:arrays}

We detail the argument of \cite[Theorem 9.1]{A}. Its dimension estimate is related to the design bounds of Ray-Chaudhuri and Wilson~\cite{RW75}.

\begin{lemma}\label{lem:arraycheck}
Let \(\Gamma\) be partitioned into \(\mathcal P\), with \(k=|\Gamma|\ge(10t)^8\), \(t\ge1\), and part sizes at least \(k^{3/4}\). Suppose a coherent configuration on \(V=\Gamma\sqcup\mathcal P\) of arity at least \(45t\) respects the sorts and membership, and every part is \(40t\)-homogeneous. Put \(a\sim b\) if \(b\) is the unique member of its part of color \(\chi(a,b)\) over \(a\). This is an equivalence relation giving either a bijection or the empty relation between any two parts. If it is equality then all colors on \(\Gamma^t\) are invariant under the product of the symmetric groups on the parts.
\end{lemma}

\begin{proof}
For \(|u|\le5t\) let \(E(u)\) consist of the letters whose color over \(u\) occupies at most half their part. This test is determined by \(\chi(u,a)\). Extend by the unique part containing \(a\), then count letters in that part with and without the color constraint. These tests use membership and two extra places. The sets \(E(u)\) can only grow when entries are appended to \(u\), and \(E(())=\varnothing\). Any set definable over \(u\) and occupying at most half of a particular part has its intersection with that part contained in \(E(u)\).

\paragraph{A dimension bound.}
We show that for \(j=|u|\) with \(1\le j\le5t\) each part \(\Delta\) of size \(m\) satisfies
\begin{equation}\label{eq:fisher}
                 |E(u)\cap\Delta|<2j .
\end{equation}
Otherwise take a union \(D\) of color classes over \(u\) within \(\Delta\) with \(2j\le|D|\le m-2j\). A single exceptional class of size at least \(2j\) works. If none exists, accumulate smaller exceptional classes until the lower bound is reached, using fewer than \(4j\) points. For \(v\in V^j\) and \(a\in\Delta\) let \(g_v(a)\) indicate that \(\chi(v,a)\) is among the colors selected for \(D\). Choose \(\lfloor m/2\rfloor\) disjoint pairs \((a_i,b_i)\) of points of \(\Delta\). For each set \(I\) of \(2j\) pair indices use the vector
\[
  F_I(v)=\prod_{i\in I}\bigl(g_v(a_i)-g_v(b_i)\bigr),
      \qquad v\in V^j .
\]
An inner product of two vectors uses at most \(8j\le40t\) different points of \(\Delta\). It is unchanged upon replacing these by any equally long list of distinct points there, by homogeneity and counting extensions by the \(j\) entries of \(v\), since \(9j\le45t\). For different index sets, reversing a pair in exactly one changes the sign, proving orthogonality. For the norm, arrange that each first entry lies in \(D\) and each second outside \(D\). The coordinate at \(u\) is then one, proving positivity. It follows that
\[
 (m/(5j))^{2j}\le\binom{\lfloor m/2\rfloor}{2j}\le |V|^j\le(2k)^j .
\]
This would give \(k^{3/2}\le m^2\le1250t^2 k\), impossible. This proves \eqref{eq:fisher}.

\paragraph{Naming parts and matching letters.}
Appending a tuple of part names to \(u\) leaves \(E(u)\) unchanged within the length bound. For one added name, the union of \(E(u,\Delta')\) over all parts \(\Delta'\) is definable over \(u\), by counting witnesses to the test above. Each part contains at most \(10t|\mathcal P|\le10tk^{1/4}\le k^{3/4}/2\) letters of this union. It is therefore contained in \(E(u)\), proving equality by monotonicity. Repeat for the other names.

In particular within a part all letters have the same color over any one part name. Also \(a\sim b\) is equivalent to \(b\in E(a)\) by \eqref{eq:fisher}. Suppose this holds for \(a\in\Delta\), \(b\in\Delta'\). For each \(a'\in\Delta\) the number of related letters in \(\Delta'\) is constant by counting over \((a',\Delta')\), hence is one. The reverse fiber size is likewise constant, namely \(|\Delta|/|\Delta'|\). It is at most \(|\Delta|/2\), so the reverse fiber in \(\Delta\), being the restriction of a set definable over \(b\), lies in \(E(b)\). Its size must therefore be one. This proves symmetry and the bijection assertion. Reflexivity follows by equality of coordinates. The union of \(E(b)\) over \(b\in E(a)\) is definable over \(a\) and meets each part in at most \(|\mathcal P|\) letters. It lies in \(E(a)\), proving transitivity.

\paragraph{Excluding higher dependencies.}
Assume \(\sim\) is equality and two tuples with the same equality pattern and corresponding part memberships have different colors. Delete repeated coordinates, retaining different colors by the coordinate selection property. Let \(z\) list the parts of the resulting entries, so \(|z|\le t\). Among lists of part names drawn from \(z\) with repetitions choose \(\Delta_1,\ldots,\Delta_j\) of minimum length for which the injective tuples in the product have more than one color over \(z\). There is such a list with \(j\le t\). Take one nonempty class \(R\) of density at most half among these injections. For each missing position \(i\), minimality and extension counting over \(z\) give a constant positive number \(d_i\le|\Delta_i|/2\) of completions of every injective partial tuple \(v\) on the other positions. The named part constraint is visible over \(z\), so these completions are in \(E(v,z)=E(v)\). This excludes \(j=1,2\), since \(E(())\) is empty and \(E(a)=\{a\}\). Also \(d_i<2t\).

Fix an injective tail \(u\) for positions \(4,\ldots,j\), and put \(N(a,b)=\{c:(a,b,c,u)\in R\}\). Independently sample \(2t\) letters \(a_p\) from \(\Delta_1\) and \(2t\) letters \(b_q\) from \(\Delta_2\), uniformly with replacement. The probability of a repetition in the tuple \(u^*\) comprising the tail and all sampled letters is at most \(20t^2/k^{3/4}\). For two distinct index pairs with \(p\ne p'\), condition on all samples except \(a_{p'}\). An intersection of \(N(a_p,b_q)\) and \(N(a_{p'},b_{q'})\) is possible for at most \(d_3d_1<4t^2\) values of \(a_{p'}\). Indeed there are at most \(d_3\) choices of the common third letter and at most \(d_1\) completions for each. When \(p=p'\) vary \(b_{q'}\) instead. Since
\[
          20t^2+(2t)^4\,4t^2<k^{3/4},
\]
there is an injective choice with all \(4t^2\) sets nonempty and disjoint. They lie in \(E(u^*)\cap\Delta_3\) by monotonicity. But \(|u^*|<5t\) and \(4t^2>10t\) for \(t\ge3\), contradicting \eqref{eq:fisher}. Thus equality patterns and part memberships suffice for length \(t\), as asserted.
\end{proof}

\clearpage
\phantomsection

\end{document}